\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Frobenius Orbits of Cyclotomic Symbols and a Weight-Two Inverse-Limit Obstruction},pdfauthor={Chunping Zeng},pdfsubject={Delta-rings, q-de Rham prisms, Milnor K-theory, derived inverse limits, and syntomic cohomology},pdfkeywords={big Witt vectors, delta-rings, q-de Rham prism, Milnor K2, tame symbols, derived inverse limits, Galois cohomology, syntomic cohomology}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\W}{\mathbf W}
\newcommand{\Lim}{\varprojlim}
\newcommand{\LimOne}{\varprojlim\nolimits^{1}}
\newcommand{\Rlim}{\operatorname*{Rlim}}
\newcommand{\KTwo}{K_{2}^{\mathrm M}}

\newcommand{\HomZ}{\operatorname{Hom}_{\Z}}
\newcommand{\ExtZ}{\operatorname{Ext}^{1}_{\Z}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\TC}{\operatorname{TC}}

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}

\title[Frobenius Orbits and a Weight-Two Obstruction]{Frobenius Orbits of Cyclotomic Symbols\\ and a Weight-Two Inverse-Limit Obstruction}
\author{Chunping Zeng}
\date{}

\begin{document}

\begin{abstract}
Big Witt vectors organize the binomial additivity defect across all positive integer ghost indices.  At an odd prime $p$, restriction to the truncation set $\{1,p\}$ recovers the integral polynomial
\[
 L_{2,p}(x)=p^{-1}\bigl((1+x)^p-1-x^p\bigr).
\]
This polynomial is shown to be the $\delta$-coordinate for the Frobenius lift $q\mapsto q^p$ on $\Zp[[q-1]]$.  Moreover, the cyclotomic divisors $\Phi_{p^n}(q)$ form the Frobenius orbit of the distinguished element $[p]_q$, thereby placing the construction over the $q$-de Rham prism.

For $K=\Frac(\Zp[[x]])$, the symbols $\{1+x,\Phi_{p^n}(1+x)\}$ have exact order $p^n$ and diagonal tame-symbol residues.  Their infinite support contradicts solvability of the Roos equations and proves
\[
 \LimOne_n H^1(K,\mu_{p^n}^{\otimes2})\neq0.
\]
The argument is generalized to abstract Frobenius families satisfying explicit residue and roots-of-unity conditions.  These conditions are verified on $W(k)[[x]]$, with Witt Frobenius on coefficients and $q\mapsto q^p$ on the variable, for every perfect field $k$ of characteristic $p$.  They are also verified over every standard Breuil--Kisin prism base $W(k)[[u]]$, with $\varphi(u)=u^p$ and the same lift on $q$; the residue fields $\Frac(W(k)[[u]])(\zeta_{p^n})$ again have exactly $\mu_{p^n}$ as their $p$-primary roots of unity.  The standard Breuil--Kisin lift is proved not to descend through any of the chosen Eisenstein quotient coordinates.  For a finite ramified extension $K/\Qp$, no Frobenius lift exists on $\mathcal O_K$ or $\mathcal O_K[[x]]$.  For data whose divisor orbit is a standard Lubin--Tate division tower, a complete classification is obtained: necessarily $F=\Qp$, $\pi=p$, $t=1+cx$, and $[p](X)=X\Phi_p(1+cX)$ with $c^{p-1}=1$, and the Frobenius lift is also determined.  Each of these $p-1$ linear representatives is a coordinate transform of the standard $q$-de Rham datum.  A stable-categorical formulation identifies the obstruction with a homotopy group of a derived inverse limit.  Jannsen's continuous \'etale formalism further identifies it with the nonzero kernel of the natural map from $H^2_{\mathrm{cont}}(K,\Zp(2))$ to the inverse limit of the finite-coefficient $H^2$-groups.  For every field $F$ of characteristic different from $p$, the weight-two comparison maps are also shown to identify $\KTwo(F)[p^\infty]$ with the $p$-primary torsion of $H^2_{\mathrm{cont}}(F,\Zp(2))$.  In the Frobenius families, the quotient of this torsion group by its maximal divisible subgroup consequently has $\bigoplus_{n\geq1}\Z/p^n\Z$ as a split quotient.  Compatibility between tame symbols and étale residues turns the diagonal residue formula into a nonvanishing formula for the Galois-symbol images of the Frobenius symbols.  The resulting classes are compatible with coefficient reduction and give an embedded copy of $\bigoplus_{n\geq1}\Z/p^n\Z$ in the $p$-primary torsion of $\Lim_rH^2(K,\mu_{p^r}^{\otimes2})$.  Compatibility of Chern classes with Bockstein maps lifts this explicit subgroup canonically to continuous étale $H^2$, on which the comparison to the ordinary inverse limit remains injective.  In the $q$-de Rham case, Frobenius pullback satisfies $\varphi^*\widetilde{\mathfrak a}_n=p\widetilde{\mathfrak a}_{n+1}$, with the same relation for the finite-coefficient inverse-limit classes and a compatible relation for their diagonal Kummer residues.  On the regular open models $U_n=\operatorname{Spec}\Zp[[x]][1/f_n]$, syntomic first Chern classes and cup products construct integral $p$-adic classes whose finite-coefficient reductions have precisely the Galois-symbol classes as their generic-fibre restrictions; these realizations are compatible with Frobenius.  Their generic restrictions lift $\mathfrak a_n$ to continuous étale $H^2$.  An integral Bockstein comparison with Tate's cup-product Galois symbol identifies these geometric lifts with the normalized torsion lifts and proves that they have exact order $p^n$.  The multiplicative filtered cyclotomic-trace formalism further identifies each integral syntomic symbol with the weight-two realization of the corresponding algebraic $K$-theory Steinberg symbol through Selmer $K$-theory, compatibly with Frobenius.  The construction of prismatic residues and a realization on the Cartier--Witt stack remain separate open problems.
\end{abstract}

\maketitle


\tableofcontents

\section{Introduction}\label{sec:introduction}

The $p$-typical Witt vector construction isolates the powers of a single prime, whereas the big Witt construction retains every positive integer ghost index.  The first part of this paper uses the big construction to study the binomial polynomials
\[
 B_n(x)=(1+x)^n-x^n-1
\]
and the total class
\[
 \mathcal K=[1+x]-[x]-[1]\in\W(\Z[x]).
\]
Restriction to $\{1,p\}$ produces the integral Fermat-defect polynomial $L_{2,p}$.  Composite ghost indices define a connecting class whose mixed Frobenius difference is nonzero and whose values admit no additive decomposition into two one-prime functions.

The polynomial $L_{2,p}$ also has a structural interpretation.  On $A=\Zp[[x]]$, write $q=1+x$ and consider the Frobenius lift determined by $\varphi(q)=q^p$.  The associated $\delta$-operator satisfies
\[
 \delta(x)=L_{2,p}(x).
\]
If $f_1=[p]_q$, then $f_n=\Phi_{p^n}(q)$ equals $\varphi^{n-1}(f_1)$.  Thus the cyclotomic height-one primes used in the arithmetic part of the paper are not an unrelated auxiliary family: they are the Frobenius orbit of the distinguished generator of the $q$-de Rham prism $(A,(f_1))$.  Prisms and their relation to $q$-de Rham cohomology were introduced by Bhatt and Scholze \cite{BhattScholzePrisms}.

Milnor $K_2$ supplies the arithmetic realization.  For $K=\Frac(\Zp[[x]])$, define
\[
 \alpha_n=\{q,f_n\}=\{q,\varphi^{n-1}(f_1)\}.
\]
The Steinberg relation shows that $p^n\alpha_n=0$.  The tame symbol at $(f_n)$ is a primitive $p^n$th root of unity, and the tame symbols at all other members of the family are trivial.  Consequently, $\alpha_n$ has exact order $p^n$.

A fixed class in $\KTwo(K)$ has finite tame-symbol support.  If the diagonal system $(\alpha_n)$ lay in the image of the Roos operator for the tower $(\KTwo(K)[p^n],p)$, one fixed class would have nontrivial residue at every $(f_n)$.  This contradiction proves
\[
 \LimOne_n(\KTwo(K)[p^n],p)\neq0.
\]
The norm residue sequence in weight two then gives the principal cohomological assertion
\begin{equation}\label{eq:intro-main}
 \LimOne_n H^1(K,\mu_{p^n}^{\otimes2})\neq0.
\end{equation}
The proof uses no countability hypothesis on a reduced torsion quotient, no completeness assertion for $K_2$, and no equivalence between failure of the Mittag--Leffler condition and nonvanishing of $\LimOne$.  Since the coefficient projections in the Tate system induce multiplication by $p$ on the $K_2$-torsion tower, Jannsen's general continuous \'etale exact sequence also yields
\begin{equation}\label{eq:intro-continuous-kernel}
 \ker\!\left(H^2_{\mathrm{cont}}(K,\Zp(2))
 \longrightarrow\Lim_nH^2(K,\mu_{p^n}^{\otimes2})\right)\neq0.
\end{equation}
This consequence uses only the general derived-limit formalism and does not require a finiteness hypothesis on $K$.

A separate comparison identifies the continuous torsion itself.  For an arbitrary field $F$ of characteristic different from $p$, put $D_F=H^1(F,\Qp/\Zp(2))$ and let $\operatorname{Div}(D_F)$ be its maximal divisible subgroup.  Tate's continuous cohomology and Jannsen's comparison theorem give
\[
 D_F/\operatorname{Div}(D_F)
 \cong H^2_{\mathrm{cont}}(F,\Zp(2))\{p\}.
\]
Levine's arbitrary-field calculation of $H^1_{\mathrm{cont}}(F,\Zp(2))$ in terms of $K_3^{\mathrm{ind}}(F)$ identifies the maximal divisible subgroup with the colimit of the left-hand terms in the weight-two sequences \cite[Theorem~4.13]{LevineIndecomposable}.  The resulting natural isomorphism is
\begin{equation}\label{eq:intro-k2-comparison}
 \KTwo(F)[p^\infty]\cong H^2_{\mathrm{cont}}(F,\Zp(2))\{p\}.
\end{equation}
For every cyclotomic Frobenius datum, the reduced tame-symbol construction therefore also gives a split surjection from the quotient of the continuous torsion by its maximal divisible subgroup onto $\bigoplus_{n\geq1}\Z/p^n\Z$.  This statement about torsion is independent of the nonzero derived-limit kernel in~\eqref{eq:intro-continuous-kernel}.

The same residue argument applies to an abstract Frobenius family satisfying four explicit conditions: pairwise distinct principal prime divisors, unitarity away from the diagonal divisor, prescribed cyclotomic residue fields, and the factorization needed for the Steinberg torsion identity.  The resulting criterion isolates precisely what is needed for~\eqref{eq:intro-main} and allows other arithmetic base rings to be tested without changing the proof.  For every such datum and every $r\geq1$, compatibility of the Galois symbol with étale residues \cite[Proposition~7.5.1 and Remark~7.5.2]{GilleSzamuely} gives a cohomological diagonal formula.  The Kummer image of the diagonal root of unity is nonzero: otherwise a $p^r$th root would produce a primitive $p^{n+r}$th root of unity, contrary to the residue-field hypothesis.  Thus the Galois-symbol image of $\alpha_n$ has nonzero residue at $\mathfrak q_n$ and zero residue at every other member of the family.

The abstract criterion has a substantial supply of examples.  For every perfect field $k$ of characteristic $p$, Witt Frobenius on $W(k)$ and the lift $q\mapsto q^p$ define a cyclotomic Frobenius datum on $W(k)[[x]]$.  Its residue fields are $\Frac(W(k))(\zeta_{p^n})$, and a valuation argument proves that their $p$-primary roots of unity are precisely $\mu_{p^n}$.  Thus all the obstruction, torsion, and syntomic conclusions hold over these unramified bases; see Proposition~\ref{prop:witt-base-families} and Corollary~\ref{cor:witt-base-conclusions}.  The same four conditions are verified over the standard Breuil--Kisin prism base $\mathfrak S=W(k)[[u]]$, with $\varphi(u)=u^p$ and $q\mapsto q^p$ on an additional variable.  On $A_{\mathrm{BK}}=\mathfrak S[[x]]$, Weierstrass division gives residue fields $\Frac(\mathfrak S)(\zeta_{p^n})$.  Eisenstein ramification at the height-one prime $(p)$ of $\mathfrak S$ proves the required roots-of-unity bound, so the same conclusions hold over every such Breuil--Kisin base, including bases attached to totally ramified $p$-adic fields.  Proposition~\ref{prop:breuil-kisin-families} and Corollary~\ref{cor:breuil-kisin-conclusions} also identify the integral syntomic classes with weight-two cyclotomic-trace realizations on these open models.  Two valuation arguments then settle the standard descent and Lubin--Tate replacements.  The standard Breuil--Kisin lift never descends through the chosen Eisenstein quotient coordinates (Proposition~\ref{prop:bk-no-descent}).  More decisively, if $K/\Qp$ is finite and ramified, then $\mathcal O_K$ and $\mathcal O_K[[x]]$ admit no Frobenius lift at all; evaluation at $x=0$ reduces the power-series assertion to the coefficient ring (Proposition~\ref{prop:no-ramified-frobenius-lift} and Corollary~\ref{cor:no-ramified-power-series-lift}).  For a standard Lubin--Tate division tower, the first-layer roots-of-unity condition already forces the multiplicative choice when $t=1+x$ (Proposition~\ref{prop:lubin-tate-rigidity} and Corollary~\ref{cor:lt-no-nonmultiplicative-datum}).  The full tower determines every datum with an arbitrary unit: $F=\Qp$, $\pi=p$, $t=1+cx$, and $[p](X)=X\Phi_p(1+cX)$ with $c^{p-1}=1$, while $\varphi(x)=[p](x)$.  Conversely, every such $c$ gives a datum, and the coordinate change $x\mapsto cx$ identifies it with the standard $q$-de Rham datum (Theorem~\ref{thm:lt-complete-classification}).

These finite-level classes are compatible as $r$ varies.  Their inverse limits $\mathfrak a_n$ have exact order $p^n$, and evaluation of the $n$th coefficient level at $\mathfrak q_n$ proves that the resulting homomorphism
\begin{equation}\label{eq:intro-inverse-limit-torsion}
 \bigoplus_{n\geq1}\Z/p^n\Z\longrightarrow
 \left(\Lim_rH^2(K,\mu_{p^r}^{\otimes2})\right)\{p\}
\end{equation}
is injective.  This explicit torsion subgroup lies in the ordinary inverse limit on the right-hand side of~\eqref{eq:intro-continuous-kernel}; it is a separate assertion from nonvanishing of the kernel on the left-hand side.

A general Bockstein comparison, with the sign in Levine's Chern-class product formula normalized explicitly, identifies the composite of the continuous torsion isomorphism~\eqref{eq:intro-k2-comparison} with the map to the finite-coefficient inverse limit.  Combining this normalization with Levine's integral Chern--Bockstein square and integral product formula shows that the normalized isomorphism $\Theta_F$ is precisely the restriction to $p$-primary torsion of Tate's integral cup-product Galois symbol $h_F^2$; see Proposition~\ref{prop:integral-galois-symbol-comparison}.  Consequently, the classes $\mathfrak a_n$ have canonical lifts $\widetilde{\mathfrak a}_n$ to $H^2_{\mathrm{cont}}(K,\Zp(2))\{p\}$.  They again generate an embedded copy of $\bigoplus_{n\geq1}\Z/p^n\Z$, and the comparison map is injective on this explicit subgroup.  Thus the nonzero derived-limit kernel in~\eqref{eq:intro-continuous-kernel} has trivial intersection with the subgroup generated by the canonical Frobenius lifts.

For the $q$-de Rham lift $\varphi(q)=q^p$, all these constructions are compatible with Frobenius.  The symbol identity $\varphi_*(\alpha_n)=p\alpha_{n+1}$ induces the same shift-and-multiplication relation for $\mathfrak a_n$ and $\widetilde{\mathfrak a}_n$.  At the diagonal divisor, $\varphi$ has ramification index one and induces $L_n\to L_{n+1}$, $\zeta_{p^n}\mapsto\zeta_{p^{n+1}}^p$; naturality of étale residues and Kummer classes gives the matching relation for $\kappa_n$.  On either explicit torsion subgroup, Frobenius pullback is therefore the injective map $e_n\mapsto pe_{n+1}$; see Proposition~\ref{prop:qdr-frobenius-compatibility}.

Derived inverse limits also admit a stable-categorical formulation.  If $H(A_n)$ is the Eilenberg--Mac Lane spectrum of an abelian group $A_n$, the Milnor exact sequence identifies
\[
 \LimOne_n A_n\cong\pi_{-1}\Rlim_n H(A_n).
\]
Thus~\eqref{eq:intro-main} is a nonvanishing statement for a homotopy group of a derived limit, not merely for an auxiliary cokernel.  This formulation is compatible with later sheaf-theoretic and localizing-invariant refinements.

The continuous \'etale interpretation in~\eqref{eq:intro-continuous-kernel} does not by itself identify the Galois cohomology groups in~\eqref{eq:intro-main} with prismatic or syntomic cohomology.  A realization is nevertheless available on the regular open models $U_n=\operatorname{Spec}A[1/f_n]$.  Bhatt--Lurie's integral syntomic first Chern class applies directly to the units $q$ and $f_n$, and their cup product defines $\alpha_n^{\mathrm{syn}}\in H^2_{\mathrm{syn}}(U_n,\Zp(2))$.  The general comparison theorem of Bhatt--Mathew identifies its finite-coefficient generic-fibre restrictions with $h^2_{K,p^r}(\bar\alpha_n)$.  These integral classes satisfy the same Frobenius shift-and-multiplication relation as $\mathfrak a_n$, and their generic restrictions $\widehat{\mathfrak a}_n$ lift $\mathfrak a_n$ to $H^2_{\mathrm{cont}}(K,\Zp(2))$; see Propositions~\ref{prop:qdr-syntomic-realization} and~\ref{prop:integral-syntomic-realization}.  Bhatt--Lurie's weight-one generic-fibre comparison identifies $\widehat{\mathfrak a}_n$ with $h_K^2(\alpha_n)$, and the integral Bockstein comparison therefore gives $\widehat{\mathfrak a}_n=\widetilde{\mathfrak a}_n$.  Since $\alpha_n$ has exact order $p^n$ and $c_K(\widehat{\mathfrak a}_n)=\mathfrak a_n$, the geometric continuous lift also has exact order $p^n$.  More generally, for every qcqs scheme $X$ and units $u,v$, the multiplicative filtered map from $p$-completed algebraic $K$-theory to Selmer $K$-theory sends the canonical weight-two lift of $\{u,v\}$ to $c_{1,X}^{\mathrm{syn}}(u)\smile c_{1,X}^{\mathrm{syn}}(v)$.  Its projection to $\TC$ is the weight-two component of the $p$-completed cyclotomic trace; see Proposition~\ref{prop:general-symbol-trace}.  Thus $\alpha_n^{\mathrm{syn}}$ is precisely the weight-two syntomic realization of the Steinberg symbol $\{q,f_n\}$ in $K_2(U_n)$, and this realization is Frobenius-natural by Corollary~\ref{cor:cyclotomic-symbol-trace-realization}.  A prismatic residue at the removed divisor $(f_n)$ and a realization on the Cartier--Witt stack \cite{BhattLurieAbsolute,BhattMorrowScholzeTHH} remain open.

Section~\ref{sec:preliminaries} fixes notation.  Sections~\ref{sec:defect} and~\ref{sec:delta-prism} treat the defect polynomial and its $\delta$-ring interpretation.  Sections~\ref{sec:witt-total} and~\ref{sec:k2q} treat big Witt classes and classical cross-prime relations in $K_2(\Q)$.  Section~\ref{sec:derived} establishes the general derived-limit criteria.  Section~\ref{sec:explicit} proves the explicit obstruction, Section~\ref{sec:general-frobenius} gives the abstract Frobenius-family criterion, and Section~\ref{sec:stable} contains the stable formulation.  Open problems are collected in Section~\ref{sec:questions}.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Big Witt vectors and truncation sets}

\begin{definition}\label{def:truncation}
A \emph{truncation set} is a nonempty subset $S\subseteq\mathbf N$ such that $d\in S$ whenever $n\in S$ and $d\mid n$.  The set of prime-power divisors of $n$, including $1$, is denoted by $E_{\mathrm{loc}}(n)$, and $N_{\mathrm{cross}}(n)$ is its complement in the set of all divisors of $n$.
\end{definition}

For a commutative ring $R$, let $\W(R)$ denote the ring of big Witt vectors.  Its ghost components are the natural transformations
\[
 w_n:\W(R)\longrightarrow R,\qquad n\geq1,
\]
characterized by $w_n([r])=r^n$ on Teichm\"uller representatives and by the property that $(w_n)$ is a ring homomorphism to the product ring $R^{\mathbf N}$.  Addition and multiplication are determined by polynomial identities with integral coefficients; see \cite{HesselholtWitt}.  If $S$ is a truncation set, the corresponding truncated Witt ring is denoted by $\W_S(R)$, and the natural restriction is written $\W(R)\to\W_S(R)$.

For a prime $p$, write $\W_2^{(p)}(R)$ for $\W_{\{1,p\}}(R)$.  Its ghost coordinates are
\begin{equation}\label{eq:p-ghost}
 (a_0,a_1)\longmapsto (a_0,\ a_0^p+p a_1).
\end{equation}
The Teichm\"uller representative and Verschiebung satisfy
\begin{equation}\label{eq:teich-v}
 [r]=(r,0),\qquad V(y)=(0,y)
\end{equation}
in these coordinates.  The Frobenius endomorphisms $F_m$ satisfy $w_n(F_m(a))=w_{mn}(a)$.  When $R$ is $\Z$-torsionfree, these identities characterize $F_m$ because the ghost map is injective.  The general construction is given in \cite{HesselholtWitt}.

\subsection{Milnor \texorpdfstring{$K_2$}{K2} and tame symbols}

For a field $F$, the Milnor group $\KTwo(F)$ is
\[
 F^\times\otimes_{\Z}F^\times
 \Big/\bigl\langle a\otimes(1-a):a\in F\setminus\{0,1\}\bigr\rangle,
\]
and the class of $a\otimes b$ is written $\{a,b\}$.  The relations include bimultiplicativity, antisymmetry, and the Steinberg relation $\{a,1-a\}=0$.  Matsumoto's theorem identifies this presentation with Quillen's $K_2(F)$; see \cite[Chapter~III]{WeibelKbook}.

If $v$ is a discrete valuation on $F$, with residue field $\kappa(v)$, the tame symbol is normalized by
\begin{equation}\label{eq:tame-definition}
 \partial_v\{a,b\}=(-1)^{v(a)v(b)}
 \overline{a^{v(b)}b^{-v(a)}}\in\kappa(v)^\times.
\end{equation}
This is the convention of \cite[Chapter~III]{WeibelKbook}.  In particular, if $v(a)=1$ and $v(b)=0$, then $\partial_v\{a,b\}=\overline{b}^{-1}$.

\subsection{Countable inverse systems}

All inverse systems below are indexed by positive integers.  For $(M_n,f_n)$, where $f_n:M_{n+1}\to M_n$, the Roos operator is
\begin{equation}\label{eq:roos-operator}
 \Delta:\prod_n M_n\longrightarrow\prod_n M_n,
 \qquad (m_n)\longmapsto(m_n-f_n(m_{n+1})).
\end{equation}
By definition,
\[
 \Lim_n M_n=\ker\Delta,\qquad \LimOne_n M_n=\coker\Delta.
\]
The inverse system satisfies the \emph{Mittag--Leffler condition} if, for each $n$, the images of $M_m$ in $M_n$ stabilize as $m\to\infty$.  Mittag--Leffler systems have vanishing $\LimOne$, and a short exact sequence of countable inverse systems gives the usual six-term sequence ending in the three derived limits; see \cite[Tags~07KV and~0CQA]{Stacks}.  Nonvanishing of $\LimOne$ implies failure of Mittag--Leffler, but the converse is false.  Example~\ref{ex:torsion-complete} makes this distinction explicit.
\section{The integral additivity defect}\label{sec:defect}

Throughout this section, $p$ is an odd prime.

\begin{definition}\label{def:L2p}
The \emph{integral Fermat-defect polynomial} is
\[
 L_{2,p}(x)=\frac{(1+x)^p-1-x^p}{p}
 =\sum_{k=1}^{p-1}\frac1p\binom{p}{k}x^k
 \in\Z[x].
\]
For an integer $a$ prime to $p$, its \emph{Fermat quotient} is
\[
 q_p(a)=\frac{a^{p-1}-1}{p}\in\Z.
\]
\end{definition}

\begin{theorem}\label{thm:L-identities}
The polynomial $L_{2,p}$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item It satisfies the exact identities
 \begin{equation}\label{eq:L-difference}
  L_{2,p}(x)=q_p(1+x)-q_p(x)
 \end{equation}
 as rational functions, and
 \begin{equation}\label{eq:L-symmetry}
  L_{2,p}(-1-x)=L_{2,p}(x).
 \end{equation}
 \item There is a unique polynomial $M_{2,p}\in\Z[y]$ such that
 \begin{equation}\label{eq:M-definition}
  L_{2,p}(x)=M_{2,p}(x(1+x)).
 \end{equation}
 Its degree is $(p-1)/2$ and its leading coefficient is $1$.
 \item Its values at the three symmetric specializations are
 \begin{equation}\label{eq:L-special-values}
  L_{2,p}(0)=L_{2,p}(-1)=0,
  \qquad L_{2,p}(-1/2)=\frac{2^{1-p}-1}{p}.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Equation~\eqref{eq:L-difference} follows by expanding $p(q_p(1+x)-q_p(x))$.  Direct substitution and the oddness of $p$ give
\[
 pL_{2,p}(-1-x)=(-x)^p-1-(-1-x)^p
 =(1+x)^p-1-x^p,
\]
which proves~\eqref{eq:L-symmetry}.

Let $\iota(x)=-1-x$ and $y=x(1+x)$.  An $\iota$-invariant polynomial $f\in\Z[x]$ has even degree, because comparison of leading terms in $f(x)=f(-1-x)$ forces the degree $d$ to satisfy $(-1)^d=1$.  If $d=2m$, subtracting the leading coefficient times $y^m$ lowers the degree without destroying integrality or invariance.  Induction on degree therefore gives $f\in\Z[y]$.  Applying this to~\eqref{eq:L-symmetry} proves the existence in~\eqref{eq:M-definition}.  Uniqueness follows because $y$ is transcendental over $\Q$.  The term $x^{p-1}$ in $L_{2,p}$ has coefficient $1$, and it must arise from the top term $y^{(p-1)/2}$; this proves the degree and leading-coefficient assertions.

The first two values in~\eqref{eq:L-special-values} come directly from Definition~\ref{def:L2p}.  At $x=-1/2$, the oddness of $p$ gives
\[
 pL_{2,p}(-1/2)=(1/2)^p-1-(-1/2)^p=2^{1-p}-1,
\]
which proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:fermat-average}
For every positive integer $b$ prime to $p$,
\begin{equation}\label{eq:fermat-average}
 q_p(b)=\frac1b\sum_{j=0}^{b-1}L_{2,p}(j).
\end{equation}
If $a$ and $b$ are integers prime to $p$, define the \emph{depth} $d_p(a,b)$ to be the $p$-adic valuation of $q_p(ab)-q_p(a)-q_p(b)$.  Then
\begin{equation}\label{eq:depth}
 q_p(ab)=q_p(a)+q_p(b)+p\,q_p(a)q_p(b),
 \qquad d_p(a,b)=1+\ord_p(q_p(a)q_p(b)).
\end{equation}
\end{proposition}

\begin{proof}
Summing~\eqref{eq:L-difference} from $j=0$ to $b-1$ gives
\[
 \sum_{j=0}^{b-1}L_{2,p}(j)
 =\frac1p\sum_{j=0}^{b-1}\bigl((j+1)^p-j^p-1\bigr)
 =\frac{b^p-b}{p}
 =b q_p(b).
\]
Division by $b$ proves~\eqref{eq:fermat-average}.  The first identity in~\eqref{eq:depth} follows from
\[
 (a+b)^{p-1}-1=(1+p q_p(a))(1+p q_p(b))-1.
\]
The depth assertion follows by taking $\ord_p$ of the remaining term $p q_p(a)q_p(b)$.
\end{proof}

\begin{corollary}\label{cor:zero-parity}
Reduce the coefficients of $L_{2,p}$ modulo $p$, and let $Z(L_{2,p})$ be its zero set in $\Fp$.  Then
\[
 Z(L_{2,p})=-1-Z(L_{2,p}),\qquad \{0,-1\}\subseteq Z(L_{2,p}),
\]
and $-1/2$ is fixed by the symmetry.  Consequently,
\begin{equation}\label{eq:parity-criterion}
 (-1)^{|Z(L_{2,p})|}=
 \begin{cases}
 -1,& p\text{ is Wieferich},\\
 \ \ 1,& p\text{ is not Wieferich}.
 \end{cases}
\end{equation}
Moreover, $a\in\Fp$ lies in $Z(L_{2,p})$ if and only if $q_p(a+1)\equiv q_p(a)\pmod p$, where representatives are chosen prime to $p$.
\end{corollary}

\begin{proof}
The symmetry and the two zeros follow from Theorem~\ref{thm:L-identities}.  By~\eqref{eq:L-special-values},
\[
 L_{2,p}(-1/2)=-\frac{q_p(2)}{2^{p-1}}.
\]
Since $2^{p-1}\equiv1\pmod p$, the fixed point $-1/2$ is a zero precisely when $q_p(2)\equiv0\pmod p$.  Removing $0$ and $-1$ leaves pairs $\{a,-1-a\}$, except for the possible fixed point.  This proves~\eqref{eq:parity-criterion}.  The final assertion is the reduction modulo $p$ of~\eqref{eq:L-difference}.
\end{proof}

The parity statement is a property of one polynomial at one prime.  It does not by itself give statistical information about Wieferich primes.
\section{The \texorpdfstring{$\delta$}{delta}-ring and \texorpdfstring{$q$}{q}-de Rham interpretation}\label{sec:delta-prism}

Fix an odd prime $p$.

\begin{definition}\label{def:delta-ring}
A \emph{$\delta$-ring} is a commutative ring $A$ equipped with a map $\delta:A\to A$ such that the map
\[
 \varphi(a)=a^p+p\delta(a)
\]
is a ring endomorphism and $\varphi$ reduces to the absolute Frobenius modulo $p$.  When $A$ is $p$-torsionfree, a $\delta$-structure is equivalent to a Frobenius lift $\varphi$, and $\delta(a)=(\varphi(a)-a^p)/p$.
\end{definition}

The general theory of $\delta$-rings and their relation to Witt vectors is discussed in \cite{BorgerWittGeometry,BhattScholzePrisms}.  The following definition is the bounded case needed here.

\begin{definition}\label{def:bounded-prism}
A \emph{prism} is a pair $(A,I)$ consisting of a $\delta$-ring $A$ and an ideal $I\subseteq A$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $I$ defines a Cartier divisor on $\operatorname{Spec}(A)$;
 \item $A$ is derived $(p,I)$-complete;
 \item $p\in I+\varphi(I)A$.
\end{enumerate}
It is \emph{bounded} if $A/I$ has bounded $p^\infty$-torsion.
\end{definition}

\begin{proposition}\label{prop:delta-on-power-series}
Let $A=\Zp[[x]]$ and $q=1+x$.  There is a unique continuous $\Zp$-algebra endomorphism $\varphi$ of $A$ satisfying $\varphi(q)=q^p$.  It determines a $\delta$-structure for which
\begin{equation}\label{eq:delta-q-x}
 \delta(q)=0,\qquad \delta(x)=L_{2,p}(x).
\end{equation}
On $\Z$, the $\delta$-structure associated with $\varphi(a)=a$ satisfies
\begin{equation}\label{eq:delta-fermat}
 \delta(a)=\frac{a-a^p}{p}=-a q_p(a)
\end{equation}
whenever $a$ is prime to $p$.
\end{proposition}

\begin{proof}
A continuous $\Zp$-algebra endomorphism of $\Zp[[x]]$ is determined by the image of $x$.  The choice
\[
 \varphi(x)=(1+x)^p-1
\]
is topologically nilpotent modulo the maximal ideal $(p,x)$, so it determines a unique continuous endomorphism with $\varphi(q)=q^p$.  Since $(1+x)^p-1\equiv x^p\pmod p$, the endomorphism lifts Frobenius.  The formula $\delta(a)=(\varphi(a)-a^p)/p$ then gives
\[
 \delta(q)=\frac{q^p-q^p}{p}=0
\]
and
\[
 \delta(x)=\frac{(1+x)^p-1-x^p}{p}=L_{2,p}(x).
\]
The assertion about $\Z$ follows by substituting $\varphi(a)=a$ and Definition~\ref{def:L2p}.
\end{proof}

For the remainder of this section, retain the $\delta$-structure of Proposition~\ref{prop:delta-on-power-series}, and put
\[
 f_1=[p]_q=\frac{q^p-1}{q-1}=\Phi_p(q),\qquad
 f_n=\Phi_{p^n}(q)\quad(n\geq1).
\]

\begin{theorem}\label{thm:q-de-rham-prism}
The pair $(A,(f_1))$ is a bounded prism.  For every $n\geq1$,
\begin{equation}\label{eq:fn-frobenius-orbit}
 f_n=\varphi^{\,n-1}(f_1).
\end{equation}
Moreover, $A/(f_1)\cong\Zp[\zeta_p]$ and $\delta(f_1)$ is a unit in $A$.
\end{theorem}

\begin{proof}
The identity $\Phi_{p^n}(q^p)=\Phi_{p^{n+1}}(q)$ gives $\varphi(f_n)=f_{n+1}$, which proves~\eqref{eq:fn-frobenius-orbit} by induction.

Weierstrass division, as in Lemma~\ref{lem:horizontal-primes}, gives
\[
 A/(f_1)\cong\Zp[x]/(\Phi_p(1+x))\cong\Zp[\zeta_p].
\]
This quotient is $p$-torsionfree, so the boundedness condition holds.  Since $f_1$ is a nonzerodivisor, $(f_1)$ defines a Cartier divisor.

The polynomial $f_1$ is monic, has constant term $p$, and satisfies $f_1\equiv x^{p-1}\pmod p$.  Consequently $x^{p-1}\in(p,f_1)$ and $f_1\in(p,x)$.  The $(p,f_1)$-adic and $(p,x)$-adic topologies therefore coincide.  The noetherian ring $A$ is classically complete for this topology and hence derived complete.

It remains to verify the third prism condition.  From $\varphi(f_1)=f_1^p+p\delta(f_1)$ and $\varphi(f_1)=f_2$, obtain
\[
 \delta(f_1)=\frac{f_2-f_1^p}{p}.
\]
The constant term of this power series is
\[
 \frac{p-p^p}{p}=1-p^{p-1},
\]
which is a unit in $\Zp$.  A power series in $\Zp[[x]]$ whose constant term is a unit is itself a unit, so $\delta(f_1)\in A^\times$.  Hence
\[
 p=\delta(f_1)^{-1}\bigl(\varphi(f_1)-f_1^p\bigr)
 \in (f_1)+\varphi((f_1))A.
\]
Thus $(A,(f_1))$ satisfies Definition~\ref{def:bounded-prism}.  It is the $q$-de Rham prism of \cite[Example~1.2.6]{BhattLurieAbsolute}.
\end{proof}

\begin{corollary}\label{cor:alpha-frobenius-orbit}
With $K=\Frac(A)$ and $q=1+x$, the symbols studied in Section~\ref{sec:explicit} satisfy
\begin{equation}\label{eq:alpha-frobenius-orbit}
 \alpha_n=\{q,f_n\}=\{q,\varphi^{\,n-1}(f_1)\}.
\end{equation}
Their diagonal divisors therefore form a single Frobenius orbit over the $q$-de Rham prism.
\end{corollary}

\begin{proof}
Equation~\eqref{eq:alpha-frobenius-orbit} is the conjunction of the definition of $\alpha_n$ in Proposition~\ref{prop:alpha-order} and~\eqref{eq:fn-frobenius-orbit}.
\end{proof}

\begin{remark}\label{rem:no-prismatic-comparison}
Theorem~\ref{thm:q-de-rham-prism} supplies a prismatic interpretation of the base ring and the divisors.  It does not, by itself, identify the Galois cohomology tower in Theorem~\ref{thm:main-cohomology} with prismatic or syntomic cohomology.  Such an identification is treated only as an open problem in Section~\ref{sec:questions}.
\end{remark}
\section{The total Witt class and composite ghost indices}\label{sec:witt-total}

\subsection{The total class and its prime-local restrictions}

\begin{definition}\label{def:total-class}
For $n\geq1$, put
\[
 B_n(x)=(1+x)^n-x^n-1\in\Z[x].
\]
The \emph{total additivity class} is
\[
 \mathcal K=[1+x]-[x]-[1]\in\W(\Z[x]).
\]
For an odd prime $p$, its restriction to $\W_2^{(p)}(\Z[x])$ is denoted by $\kappa_p$.
\end{definition}

\begin{proposition}\label{prop:total-ghost}
The ghost components of $\mathcal K$ are
\begin{equation}\label{eq:total-ghost}
 w_n(\mathcal K)=B_n(x)\qquad(n\geq1).
\end{equation}
In particular, $\mathcal K$ is nonzero.
\end{proposition}

\begin{proof}
The ghost map is additive and satisfies $w_n([r])=r^n$.  This gives~\eqref{eq:total-ghost}.  For example, $B_2(x)=2x\neq0$, and the ghost map is injective on $\W(\Z[x])$ because $\Z[x]$ is $\Z$-torsionfree.  Hence $\mathcal K\neq0$.
\end{proof}

\begin{theorem}\label{thm:local-recovery}
For every odd prime $p$,
\begin{equation}\label{eq:local-recovery}
 \kappa_p=V(L_{2,p}(x))
\end{equation}
in $\W_2^{(p)}(\Z[x])$.  The class $\kappa_p$ is nonzero.
\end{theorem}

\begin{proof}
By~\eqref{eq:p-ghost}, \eqref{eq:teich-v}, and Proposition~\ref{prop:total-ghost},
\[
 \kappa_p=(0,L_{2,p}(x))
\]
because its two ghost coordinates must be $0$ and $B_p(x)=pL_{2,p}(x)$.  Equation~\eqref{eq:teich-v} identifies this vector with $V(L_{2,p}(x))$.  Its second ghost coordinate is nonzero, so $\kappa_p\neq0$.
\end{proof}

Equation~\eqref{eq:local-recovery} is a statement inside the truncated big Witt ring.  It does not require an identification with a de Rham--Witt or prismatic cohomology group.

\subsection{The connecting layer}

\begin{definition}\label{def:connecting-class}
Let $\omega(n)$ be the number of distinct prime divisors of $n$.  The \emph{connecting class} $\mathcal C$ is the element of
\[
 \prod_{\omega(n)\geq2}\Z[x]
\]
whose $n$th coordinate is $B_n(x)$.
\end{definition}

\begin{proposition}\label{prop:connecting-filtration}
For every $n\geq1$, the divisor set of $n$ is the disjoint union of $E_{\mathrm{loc}}(n)$ and $N_{\mathrm{cross}}(n)$.  The set $N_{\mathrm{cross}}(n)$ is empty exactly when $\omega(n)\leq1$.  If $\omega(n)\geq2$, then $n\in N_{\mathrm{cross}}(n)$.  In particular, $\mathcal C$ records the ghost components omitted by the prime-power layer at precisely the indices with at least two distinct prime factors.
\end{proposition}

\begin{proof}
Every divisor either is a prime power, with $1$ regarded as the empty prime power, or has at least two distinct prime factors.  This proves the disjoint-union statement and the criterion for emptiness.  If $\omega(n)\geq2$, then $n$ divides itself and is not a prime power, so $n\in N_{\mathrm{cross}}(n)$.
\end{proof}

\begin{theorem}\label{thm:mixed-frobenius}
For distinct primes $q$ and $\ell$,
\begin{equation}\label{eq:mixed-frobenius}
 w_1\bigl((F_{q\ell}-F_q-F_\ell+1)\mathcal K\bigr)
 =B_{q\ell}-B_q-B_\ell.
\end{equation}
The linear coefficient of this polynomial is $q\ell-q-\ell$, and hence is nonzero.
\end{theorem}

\begin{proof}
The identity $w_1(F_m\mathcal K)=w_m(\mathcal K)=B_m$ and additivity of $w_1$ give the left-hand side as $B_{q\ell}-B_q-B_\ell+B_1$.  Since $B_1=0$, this proves~\eqref{eq:mixed-frobenius}.  For $n\geq2$, the linear coefficient of $B_n$ is $n$, which proves the final assertion.
\end{proof}

\begin{theorem}\label{thm:no-additive-split}
Let $S$ be a set of primes containing $3,5,7,13$.  There do not exist functions $u,v:S\to\Z[x]$ such that
\begin{equation}\label{eq:assumed-split}
 B_{q\ell}=u(q)+v(\ell)
\end{equation}
for all ordered pairs of distinct primes $q,\ell\in S$.
\end{theorem}

\begin{proof}
Assume~\eqref{eq:assumed-split}.  For distinct $q,q',\ell,\ell'\in S$, forming the alternating sum in the two variables gives
\begin{equation}\label{eq:four-point}
 B_{q\ell}-B_{q\ell'}-B_{q'\ell}+B_{q'\ell'}=0.
\end{equation}
The linear coefficient of the left-hand side is
\[
 q\ell-q\ell'-q'\ell+q'\ell'=(q-q')(\ell-\ell').
\]
For $(q,q',\ell,\ell')=(3,5,7,13)$, this coefficient is $12$, contradicting~\eqref{eq:four-point}.
\end{proof}

Theorem~\ref{thm:no-additive-split} rules out the displayed additive separation only.  It does not exclude nonlinear symmetric combinations, and it does not assert a cohomological interpretation of $\mathcal C$.
\section{Classical cross-prime relations in \texorpdfstring{$K_2(\Q)$}{K2(Q)}}\label{sec:k2q}

The following computation is Tate's theorem; a proof is given in \cite[Chapter~11]{MilnorK}.  The real place is written $\infty$, and $h_\infty$ denotes the map induced by the real Hilbert symbol.

\begin{theorem}[Tate]\label{thm:tate-q}
The tame symbols and the real Hilbert symbol induce an isomorphism
\begin{equation}\label{eq:tate-q}
 \KTwo(\Q)\xrightarrow{\ \sim\ }
 \Z/2\Z\ \oplus\ \bigoplus_{\ell\ \mathrm{odd\ prime}}\mathbf F_{\ell}^\times.
\end{equation}
The $\Z/2\Z$-coordinate is $h_\infty$, and the coordinate at an odd prime $\ell$ is $\partial_\ell$.
\end{theorem}

In~\eqref{eq:tate-q}, $\mathbf F_{\ell}$ denotes the field with $\ell$ elements; this notation is used only to avoid confusing a residue field with a Frobenius map.

\begin{proposition}\label{prop:cross-symbols}
For distinct odd primes $p$ and $\ell$,
\begin{equation}\label{eq:cross-residues}
 \partial_p\{p,\ell\}=\ell^{-1}\ \text{in }\mathbf F_{p}^\times,
 \qquad
 \partial_\ell\{p,\ell\}=p\ \text{in }\mathbf F_{\ell}^\times.
\end{equation}
At every other finite place the tame symbol is trivial, while
$h_\infty\{p,\ell\}$ is trivial because both entries are positive.

If $S$ is a finite set of odd primes, the kernel of the product of $h_\infty$ and the maps $\partial_q$ for $q\in S$ is
\[
 \bigoplus_{q\notin S,\ q\ \mathrm{odd}}\mathbf F_{q}^\times
\]
under the isomorphism~\eqref{eq:tate-q}.
\end{proposition}

\begin{proof}
The two formulas in~\eqref{eq:cross-residues} follow directly from~\eqref{eq:tame-definition}: at $p$, the entry $p$ has valuation one and $\ell$ is a unit; at $\ell$, the roles are reversed.  Every other rational prime is a unit for both entries, and both entries are positive real numbers.  The kernel statement then follows by deleting the coordinates indexed by $S$ from Tate's direct-sum decomposition.
\end{proof}

\begin{definition}\label{def:reciprocity-parity}
For distinct odd primes $p$ and $\ell$, let $h(p,\ell)\in\Z/2\Z$ be defined by
\[
 \left(\frac p\ell\right)\left(\frac\ell p\right)=(-1)^{h(p,\ell)}.
\]
\end{definition}

\begin{proposition}\label{prop:reciprocity-nonsplit}
Quadratic reciprocity gives
\begin{equation}\label{eq:reciprocity-parity}
 h(p,\ell)=\frac{p-1}{2}\frac{\ell-1}{2}\pmod2.
\end{equation}
There are no functions $f,g$, defined on a set of odd primes containing $3,5,7,13$, such that
\[
 h(p,\ell)=f(p)+g(\ell)
\]
for all distinct $p,\ell$ in that set.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:reciprocity-parity} is the standard quadratic reciprocity law; see \cite[Chapter~I]{SerreArithmetic}.  An additive expression would have zero alternating sum on any four distinct primes.  By~\eqref{eq:reciprocity-parity}, that alternating sum is
\[
 \frac{p-p'}2\frac{\ell-\ell'}2\pmod2.
\]
At $(p,p',\ell,\ell')=(3,5,7,13)$, this equals $(-1)(-3)=3\neq0$ in $\Z/2\Z$.
\end{proof}

The symbols in Proposition~\ref{prop:cross-symbols} belong to $\KTwo(\Q)$.  No map from the Witt class $\mathcal K$ or the connecting class $\mathcal C$ to these symbols is asserted.
\section{Derived limits and weight-two cohomology}\label{sec:derived}

\subsection{The completion kernel}

For an abelian group $D$, write
\[
 D[p^n]=\{d\in D:p^n d=0\},\qquad
 D[p^\infty]=\bigcup_{n\geq1}D[p^n],
\]
and let $\widehat D=\Lim_n D/p^nD$ be its $p$-adic completion.  For an arbitrary abelian group $M$, its $p$-primary torsion subgroup is also denoted by $M\{p\}:=\bigcup_{n\geq1}M[p^n]$.

\begin{theorem}\label{thm:ext-completion}
For every abelian group $D$, there is a natural exact sequence
\begin{equation}\label{eq:ext-completion}
 0\longrightarrow\LimOne_n(D[p^n],p)
 \longrightarrow\ExtZ(\Q_p/\Z_p,D)
 \longrightarrow\widehat D\longrightarrow0.
\end{equation}
The transition map on $D[p^{n+1}]$ is multiplication by $p$, and the transition map on $D/p^{n+1}D$ is the natural quotient map.
\end{theorem}

\begin{proof}
Express $\Q_p/\Z_p$ as the filtered colimit of $\Z/p^n\Z$ under the maps sending $1\bmod p^n$ to $p\bmod p^{n+1}$.  Jannsen's derived-limit sequence for continuous cohomology, applied here to the discrete module $D$ and the trivial profinite group, gives
\[
 0\to\LimOne_n\HomZ(\Z/p^n\Z,D)
 \to\ExtZ(\Q_p/\Z_p,D)
 \to\Lim_n\ExtZ(\Z/p^n\Z,D)\to0;
\]
see \cite[Section~2]{Jannsen}.  The standard resolution
$0\to\Z\xrightarrow{p^n}\Z\to\Z/p^n\Z\to0$ identifies the Hom and Ext terms with $D[p^n]$ and $D/p^nD$, respectively.  Under these identifications, restriction along the colimit maps is multiplication by $p$ on the Hom terms and the natural quotient on the Ext terms.
\end{proof}

\begin{proposition}\label{prop:ext-sufficient}
Let $D$ be a $p$-primary torsion abelian group.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item If $D$ is divisible, then $\LimOne_n(D[p^n],p)=0$.
 \item If $D[p]$ is finite, then $\LimOne_n(D[p^n],p)=0$ and the completion map in~\eqref{eq:ext-completion} is an isomorphism.
 \item If $\LimOne_n(D[p^n],p)\neq0$, then $D[p]$ is infinite and $D$ has unbounded exponent.
\end{enumerate}
\end{proposition}

\begin{proof}
If $D$ is divisible, multiplication by $p$ is surjective on every $D[p^n]$, so the tower satisfies Mittag--Leffler.  If $D[p]$ is finite, induction using the exact sequence
$0\to D[p]\to D[p^{n+1}]\xrightarrow{p}D[p^n]$ shows that every $D[p^n]$ is finite.  A tower of finite groups satisfies Mittag--Leffler because a decreasing sequence of nonempty finite images stabilizes.  The first two assertions now follow from Theorem~\ref{thm:ext-completion} and the Mittag--Leffler vanishing criterion.  If $D$ has exponent $p^N$, then $D[p^n]=D$ for $n\geq N$, and an $N$-fold iterated transition map is zero; hence the images stabilize to zero and $\LimOne$ again vanishes.  The third assertion follows by combining these three sufficient conditions.
\end{proof}

The converse of part~(c) is false, as Example~\ref{ex:torsion-complete} shows.

\begin{example}\label{ex:direct-sum-nonzero}
Let $D=\bigoplus_{i\geq1}\Z/p^i\Z$.  Then $\LimOne_n(D[p^n],p)\neq0$.  Indeed, let $a_n\in D[p^n]$ be the standard generator in coordinate $n$.  Define $b_n$ to be the same generator in coordinate $n$, regarded as an element of $D[p^{n+1}]$.  Then $b_n-pb_{n+1}=a_n$, because $b_{n+1}$ is supported in coordinate $n+1$.  Thus the Roos operator~\eqref{eq:roos-operator} does not surject onto $\prod_nD[p^n]$.
\end{example}

\begin{example}\label{ex:torsion-complete}
Let
\[
 P=\prod_{i\geq1}\Z/p^i\Z,\qquad
 B=\{b\in P:p^N b=0\text{ for some }N\}.
\]
Then $B$ is reduced, has unbounded exponent, and has infinite $B[p]$.  Nevertheless,
\begin{equation}\label{eq:torsion-complete-lim1}
 \LimOne_n(B[p^n],p)=0.
\end{equation}
To prove this, note that $B[p^n]=P[p^n]$.  Given $a_n\in B[p^n]$, define $b_n$ coordinatewise by the finite sum
\begin{equation}\label{eq:torsion-complete-solution}
 b_{n,i}=\sum_{k=0}^{i-1}p^k a_{n+k,i}.
\end{equation}
Since $p^{n+k}a_{n+k}=0$, each $p^k a_{n+k}$ is killed by $p^n$; hence $b_n\in B[p^n]$.  Equation~\eqref{eq:torsion-complete-solution} telescopes to
\[
 b_n-pb_{n+1}=a_n
\]
because the remaining term in coordinate $i$ is multiplied by $p^i=0$.  This proves~\eqref{eq:torsion-complete-lim1}.

On the other hand, the tower is not Mittag--Leffler.  For fixed $n$ and every $m>n$, the coordinate $m$ of $p^{m-n}B[p^m]$ contains the nonzero element $p^{m-n}\bmod p^m$.  If the images stabilized, their common image would be nonzero.  But an element lying in the image for every $m$ must vanish in each fixed coordinate $i$, since multiplication by $p^{m-n}$ is zero on that coordinate once $m-n\geq i$.  The intersection of the images is therefore zero, a contradiction.  Thus unbounded exponent and failure of Mittag--Leffler do not imply nonvanishing of the derived limit.
\end{example}

\subsection{Finite coefficients in weight two}

For a field $F$ of characteristic different from $p$, let $G_F$ be its absolute Galois group and define
\[
 \Lambda=\Q_p/\Z_p(2)=\varinjlim_n\mu_{p^n}^{\otimes2},
 \qquad E=H^0(F,\Lambda),\qquad D_F=H^1(F,\Lambda).
\]
All cohomology of these discrete modules is continuous Galois cohomology.  The norm residue theorem in weight two gives a natural exact sequence
\begin{equation}\label{eq:weight-two}
 0\longrightarrow K_3^{\mathrm{ind}}(F)/p^n
 \xrightarrow{\iota_n}H^1(F,\mu_{p^n}^{\otimes2})
 \xrightarrow{\varpi_n}\KTwo(F)[p^n]\longrightarrow0,
\end{equation}
where $K_3^{\mathrm{ind}}(F)=K_3(F)/K_3^{\mathrm M}(F)$; see \cite[Theorem~3.1]{FriedlanderMerkurjev} and \cite[Chapter~VI]{WeibelKbook}.  The coefficient projection
$\pi_n:\mu_{p^{n+1}}^{\otimes2}\to\mu_{p^n}^{\otimes2}$ is raising to the $p$th power.  Naturality in the finite coefficient module identifies the induced transition with the natural quotient on the left of~\eqref{eq:weight-two} and with multiplication by $p$ on the right.

\begin{proposition}\label{prop:lambda-tower}
For every field $F$ of characteristic different from $p$ and every $n\geq1$, there is a natural exact sequence
\begin{equation}\label{eq:lambda-tower}
 0\longrightarrow E/p^nE
 \longrightarrow H^1(F,\mu_{p^n}^{\otimes2})
 \longrightarrow D_F[p^n]\longrightarrow0.
\end{equation}
Under the coefficient projection $\pi_n$, the left transition is the natural quotient and the right transition is multiplication by $p$.
\end{proposition}

\begin{proof}
Multiplication by $p^n$ is surjective on the discrete module $\Lambda$, with kernel $\mu_{p^n}^{\otimes2}$.  The long exact sequence of continuous Galois cohomology therefore gives
\[
 H^0(F,\Lambda)\xrightarrow{p^n}H^0(F,\Lambda)
 \to H^1(F,\mu_{p^n}^{\otimes2})\to H^1(F,\Lambda)
 \xrightarrow{p^n}H^1(F,\Lambda).
\]
Its kernel and cokernel yield~\eqref{eq:lambda-tower}.  Compatibility of the long exact sequence with $\pi_n$ gives the two stated transition maps.
\end{proof}

\begin{theorem}\label{thm:galois-lim1-criterion}
For every field $F$ of characteristic different from $p$,
\begin{equation}\label{eq:galois-lim1-criterion}
 \LimOne_n H^1(F,\mu_{p^n}^{\otimes2})
 \cong\LimOne_n(D_F[p^n],p).
\end{equation}
In particular, the exact sequence~\eqref{eq:ext-completion} identifies this group with the kernel of
$\ExtZ(\Q_p/\Z_p,D_F)\to\widehat D_F$.
\end{theorem}

\begin{proof}
The $G_F$-invariant group $E$ is a subgroup of $\Q_p/\Z_p$ after choosing a basis of the underlying module.  Hence $E$ is either finite or divisible.  If $E$ is finite, a fixed power of $p$ kills every $E/p^nE$, so iterated transition maps are eventually zero and the tower satisfies Mittag--Leffler.  If $E$ is divisible, then $E/p^nE=0$.  In either case,
$\LimOne_n E/p^nE=0$.  The six-term derived-limit sequence associated with~\eqref{eq:lambda-tower} therefore gives~\eqref{eq:galois-lim1-criterion}.  The final assertion follows from Theorem~\ref{thm:ext-completion}.
\end{proof}

The same argument applies to the tower~\eqref{eq:weight-two}: the left inverse system has surjective transition maps, so its $\LimOne$ vanishes.  This observation is used in Theorem~\ref{thm:main-cohomology}.

\subsection{The continuous \'etale interpretation}

For a field $F$ of characteristic different from $p$, Jannsen's continuous \'etale cohomology of the Tate system
$(\mu_{p^n}^{\otimes2},\pi_n)$ is denoted by
\[
 H^i_{\mathrm{cont}}(F,\Zp(2))
 :=H^i\bigl(\operatorname{Spec}F,(\mu_{p^n}^{\otimes2},\pi_n)\bigr).
\]
It is the cohomology of an inverse system of \'etale sheaves, rather than the ordinary cohomology of the single inverse-limit sheaf.

\begin{proposition}\label{prop:continuous-etale-sequence}
For every field $F$ of characteristic different from $p$ and every $i\geq0$, there is a natural exact sequence
\begin{equation}\label{eq:continuous-etale-sequence}
 0\longrightarrow\LimOne_n H^{i-1}(F,\mu_{p^n}^{\otimes2})
 \longrightarrow H^i_{\mathrm{cont}}(F,\Zp(2))
 \longrightarrow\Lim_n H^i(F,\mu_{p^n}^{\otimes2})
 \longrightarrow0.
\end{equation}
In degree two, its left term is the weight-two derived limit appearing in Theorem~\ref{thm:galois-lim1-criterion}.
\end{proposition}

\begin{proof}
Jannsen's general derived-limit sequence for an inverse system of \'etale sheaves gives~\eqref{eq:continuous-etale-sequence}; see \cite[Equation~(3.1)]{Jannsen}.  For $X=\operatorname{Spec}F$, the equivalence between \'etale sheaves and discrete $G_F$-modules identifies the finite-coefficient groups with continuous Galois cohomology.  The coefficient maps in the Tate system are exactly the projections $\pi_n$ used in Proposition~\ref{prop:lambda-tower}, which gives the final assertion.  No finiteness or Mittag--Leffler hypothesis on the cohomology groups is required for this exact sequence.
\end{proof}

The next two results use Tate's continuous cochain cohomology for a profinite group, as constructed in \cite[Section~2]{TateContinuous}.  For an abelian group $D$, its maximal divisible subgroup is denoted by $\operatorname{Div}(D)$.

\begin{proposition}\label{prop:tate-and-divisible}
Let $F$ be a field of characteristic different from $p$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every $i\geq0$, there is a canonical isomorphism
 \begin{equation}\label{eq:etale-tate-comparison}
  H^i_{\mathrm{cont}}(F,\Zp(2))
  \cong H^i_{\mathrm{cont}}(G_F,\Zp(2)),
 \end{equation}
 where the right-hand side is Tate's continuous cochain cohomology.
 \item The connecting homomorphism associated with
 \begin{equation}\label{eq:padic-coefficients}
  0\longrightarrow\Zp(2)\longrightarrow\Qp(2)
  \longrightarrow\Qp/\Zp(2)\longrightarrow0
 \end{equation}
 induces a natural isomorphism
 \begin{equation}\label{eq:continuous-torsion-divisible}
  D_F/\operatorname{Div}(D_F)
  \xrightarrow{\;\simeq\;}
  H^2_{\mathrm{cont}}(F,\Zp(2))\{p\}.
 \end{equation}
 Moreover, the image of $H^1_{\mathrm{cont}}(G_F,\Qp(2))$ in $D_F$ is exactly $\operatorname{Div}(D_F)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every $\pi_n$ is surjective: if $\zeta\in\mu_{p^n}$, choose $\eta\in\mu_{p^{n+1}}$ with $\eta^p=\zeta$; then $\eta^{\otimes2}$ maps to $\zeta^{\otimes2}$.  Thus the Tate system of \'etale sheaves satisfies the Mittag--Leffler condition.  Jannsen's comparison theorem for a field and a Mittag--Leffler system of sheaves gives~\eqref{eq:etale-tate-comparison}; see \cite[Theorems~2.2 and~3.2]{Jannsen}.

Tate's continuous cohomology of~\eqref{eq:padic-coefficients} gives the exact sequence
\begin{equation}\label{eq:tate-weight-two}
 H^1_{\mathrm{cont}}(G_F,\Zp(2))
 \longrightarrow H^1_{\mathrm{cont}}(G_F,\Qp(2))
 \xrightarrow{\;\psi\;}D_F
 \xrightarrow{\;\delta\;}H^2_{\mathrm{cont}}(G_F,\Zp(2))
 \longrightarrow H^2_{\mathrm{cont}}(G_F,\Qp(2)).
\end{equation}
The group $D_F$ is $p$-primary torsion: a continuous cochain into the discrete module $\Qp/\Zp(2)$ has finite image because its domain is compact, and a finite exponent kills that cochain.  Hence $\delta(D_F)$ is contained in the $p$-primary torsion.  Conversely, if $p^r x=0$ for $x\in H^2_{\mathrm{cont}}(G_F,\Zp(2))$, then the image of $x$ in $H^2_{\mathrm{cont}}(G_F,\Qp(2))$ is zero, because multiplication by $p^r$ is an automorphism of this $\Qp$-vector space.  Exactness of~\eqref{eq:tate-weight-two} therefore shows that $\delta$ induces an isomorphism from $D_F/\ker\delta$ onto the $p$-primary torsion, and $\ker\delta=\im\psi$.

The image $\im\psi$ is divisible because its source is a $\Qp$-vector space.  If $B\subseteq D_F$ is divisible, then $\delta(B)$ is a $p$-divisible subgroup of $H^2_{\mathrm{cont}}(G_F,\Zp(2))$.  Jannsen proves that continuous \'etale cohomology of a tower of finite $p$-power torsion sheaves is weakly $p$-complete and has no nonzero $p$-divisible subgroup \cite[Corollary~4.9]{Jannsen}.  Part~(a) transfers this property to continuous Galois cohomology, so $\delta(B)=0$ and $B\subseteq\ker\delta=\im\psi$.  Consequently $\im\psi=\operatorname{Div}(D_F)$, which proves~\eqref{eq:continuous-torsion-divisible}.
\end{proof}

\begin{theorem}\label{thm:arbitrary-field-k2-comparison}
For every field $F$ of characteristic different from $p$, the weight-two comparison maps induce a natural isomorphism
\begin{equation}\label{eq:arbitrary-field-k2-comparison}
 \KTwo(F)[p^\infty]
 \xrightarrow{\;\simeq\;}
 H^2_{\mathrm{cont}}(F,\Zp(2))\{p\}.
\end{equation}
Equivalently, the colimit of the maps $\varpi_n$ in~\eqref{eq:weight-two} induces an isomorphism
\[
 \KTwo(F)[p^\infty]\cong D_F/\operatorname{Div}(D_F).
\]
\end{theorem}

\begin{proof}
Put $A=K_3^{\mathrm{ind}}(F)$ and $H_n=H^1(F,\mu_{p^n}^{\otimes2})$.  The inclusions $\mu_{p^n}^{\otimes2}\hookrightarrow\mu_{p^{n+1}}^{\otimes2}$ give a direct system of the exact sequences~\eqref{eq:weight-two}.  Naturality of the Bockstein diagrams shows that its transition maps are
\[
 A/p^nA\xrightarrow{\;p\;}A/p^{n+1}A,\qquad
 H_n\longrightarrow H_{n+1},\qquad
 \KTwo(F)[p^n]\hookrightarrow\KTwo(F)[p^{n+1}].
\]
Taking filtered colimits yields the exact sequence
\begin{equation}\label{eq:divisible-weight-two-colimit}
 0\longrightarrow U_F\longrightarrow D_F
 \xrightarrow{\;\varpi_\infty\;}\KTwo(F)[p^\infty]\longrightarrow0,
 \qquad U_F:=\varinjlim_n(A/p^nA,p).
\end{equation}
The assignment $[a]_n\mapsto a\otimes p^{-n}$ identifies $U_F$ with $A\otimes_{\Z}\Qp/\Zp$; in particular, $U_F$ is divisible.

Levine's theorem for an arbitrary field gives a canonical isomorphism
\begin{equation}\label{eq:levine-arbitrary-field}
 \Lim_n A/p^nA\xrightarrow{\;\simeq\;}H^1_{\mathrm{cont}}(F,\Zp(2)),
\end{equation}
compatible with the finite-coefficient maps $\iota_n:A/p^nA\to H_n$; see \cite[Theorems~4.12 and~4.13]{LevineIndecomposable}.  Write $B=H^1_{\mathrm{cont}}(G_F,\Zp(2))$ and identify it with $\Lim_nA/p^nA$ by Proposition~\ref{prop:tate-and-divisible}(a) and~\eqref{eq:levine-arbitrary-field}.  In the notation of~\eqref{eq:tate-weight-two}, compatibility with finite coefficients gives
\begin{equation}\label{eq:psi-level-formula}
 \psi(b\otimes p^{-n})=j_n(\iota_n(b_n))\in D_F,
\end{equation}
where $b_n\in A/p^nA$ is the $n$th component of $b\in B$ and $j_n:H_n\to D_F$ is induced by $\mu_{p^n}^{\otimes2}=\Lambda[p^n]\hookrightarrow\Lambda$.  Thus $\im\psi\subseteq U_F$.  Conversely, the quotient transitions $A/p^{n+1}A\to A/p^nA$ are surjective, so every element of $A/p^nA$ occurs as the $n$th component of some $b\in B$.  Equation~\eqref{eq:psi-level-formula} therefore gives $U_F\subseteq\im\psi$.  Proposition~\ref{prop:tate-and-divisible}(b) now yields
\[
 U_F=\im\psi=\operatorname{Div}(D_F).
\]
The required isomorphism follows by combining~\eqref{eq:divisible-weight-two-colimit} with~\eqref{eq:continuous-torsion-divisible}.
\end{proof}

\begin{proposition}\label{prop:continuous-to-finite-galois-symbol}
Let $\Theta_F^\circ$ be the isomorphism~\eqref{eq:arbitrary-field-k2-comparison} constructed in Theorem~\ref{thm:arbitrary-field-k2-comparison}, and put $\Theta_F=-\Theta_F^\circ$.  Normalize the Galois symbol by the cup-product convention
\[
 h^2_{F,p^r}(\{a,b\})=h^1_{F,p^r}(a)\smile h^1_{F,p^r}(b).
\]
Let
\[
 c_F:H^2_{\mathrm{cont}}(F,\Zp(2))
 \longrightarrow\Lim_rH^2(F,\mu_{p^r}^{\otimes2})
\]
be the map in~\eqref{eq:continuous-etale-sequence}, with $r$th component $c_{F,r}$.  For every $\alpha\in\KTwo(F)[p^\infty]$, its componentwise Galois-symbol image is compatible with coefficient reduction, and
\begin{equation}\label{eq:continuous-to-finite-galois-symbol}
 c_F\bigl(\Theta_F(\alpha)\bigr)
 =\bigl(h^2_{F,p^r}(\alpha\bmod p^r)\bigr)_{r\geq1}.
\end{equation}
\end{proposition}

\begin{proof}
For every $N\geq1$, the universal coefficient boundary $\partial^K_N$ and Levine's finite-coefficient Chern class fit into the maps
\[
 K_3(F;\Z/p^N)\xrightarrow{\;c^N_{2,1}\;}H^1(F,\mu_{p^N}^{\otimes2})
 \xrightarrow{\;\varpi_N\;}\KTwo(F)[p^N].
\]
With the standard Bockstein normalization of the weight-two sequence,
\begin{equation}\label{eq:weight-two-universal-coefficient}
 \varpi_N\circ c^N_{2,1}=\partial^K_N;
\end{equation}
see \cite[Theorem~3.1]{FriedlanderMerkurjev} and \cite[Theorem~4.12]{LevineIndecomposable}.  Choose $N\geq r$ with $p^N\alpha=0$, and choose $z\in K_3(F;\Z/p^N)$ such that $\partial^K_N(z)=\alpha$.  The construction of $\Theta_F^\circ$ in Theorem~\ref{thm:arbitrary-field-k2-comparison} gives
\[
 \Theta_F^\circ(\alpha)=\delta\bigl(j_N(c^N_{2,1}(z))\bigr),
\]
where $j_N$ is induced by $\mu_{p^N}^{\otimes2}=\Lambda[p^N]\hookrightarrow\Lambda$ and $\delta$ is the connecting map in~\eqref{eq:tate-weight-two}.

Let $\beta_N:H^1(F,\mu_{p^N}^{\otimes2})\to H^2_{\mathrm{cont}}(F,\Zp(2))$ be the connecting map for
\[
 0\longrightarrow\Zp(2)\xrightarrow{p^N}\Zp(2)
 \longrightarrow\mu_{p^N}^{\otimes2}\longrightarrow0.
\]
The map of exact sequences
\[
\begin{array}{ccccccccc}
 0&\longrightarrow&\Zp(2)&\xrightarrow{p^N}&\Zp(2)&\longrightarrow&\mu_{p^N}^{\otimes2}&\longrightarrow&0\\
 &&\downarrow{\mathrm{id}}&&\downarrow{p^{-N}}&&\downarrow{j_N}&&\\
 0&\longrightarrow&\Zp(2)&\longrightarrow&\Qp(2)&\longrightarrow&\Lambda&\longrightarrow&0
\end{array}
\]
and naturality of connecting homomorphisms give $\delta\circ j_N=\beta_N$.  Compatibility of the Chern classes $c^N_{2,1}$ and $c^N_{2,2}$ with the Bockstein boundaries therefore yields
\begin{equation}\label{eq:unnormalized-chern-bockstein}
 c_{F,N}\bigl(\Theta_F^\circ(\alpha)\bigr)
 =c_{F,N}\bigl(\beta_N(c^N_{2,1}(z))\bigr)
 =c^N_{2,2}(\alpha);
\end{equation}
see the Bockstein square in \cite[p.~340]{LevineIndecomposable}.  Levine's product formula is
\[
 c^N_{2,2}(\{a,b\})=-h^1_{F,p^N}(a)\smile h^1_{F,p^N}(b)
 =-h^2_{F,p^N}(\{a,b\});
\]
see \cite[p.~330]{LevineIndecomposable}.  Extending by linearity gives $c^N_{2,2}(\alpha)=-h^2_{F,p^N}(\alpha\bmod p^N)$.  Since $\Theta_F=-\Theta_F^\circ$, equation~\eqref{eq:unnormalized-chern-bockstein} becomes
\[
 c_{F,N}\bigl(\Theta_F(\alpha)\bigr)=h^2_{F,p^N}(\alpha\bmod p^N).
\]
Since $N\geq r$, applying the coefficient reduction $\mu_{p^N}^{\otimes2}\to\mu_{p^r}^{\otimes2}$ proves the $r$th component of~\eqref{eq:continuous-to-finite-galois-symbol}.  Compatibility of the right-hand side is the same naturality of the Galois symbol.
\end{proof}

\begin{proposition}\label{prop:integral-galois-symbol-comparison}
Let $F$ be a field of characteristic different from $p$.  Tate's integral $p$-adic Kummer map and cup-product Galois symbol are denoted by
\[
 h^1_F:F^\times\longrightarrow H^1_{\mathrm{cont}}(F,\Zp(1)),
 \qquad
 h^2_F:\KTwo(F)\longrightarrow H^2_{\mathrm{cont}}(F,\Zp(2)),
\]
and are normalized by
\begin{equation}\label{eq:integral-cup-product-symbol}
 h^2_F(\{a,b\})=h^1_F(a)\smile h^1_F(b).
\end{equation}
For every $N\geq1$ and every $y\in H^1(F,\mu_{p^N}^{\otimes2})$, the integral Bockstein formula
\begin{equation}\label{eq:integral-galois-bockstein}
 \beta_N(y)=-h^2_F\bigl(\varpi_N(y)\bigr)
\end{equation}
holds, where $\beta_N$ is the connecting homomorphism in the proof of Proposition~\ref{prop:continuous-to-finite-galois-symbol}.  Consequently, the normalized comparison isomorphism is exactly the restriction of the integral cup-product Galois symbol:
\begin{equation}\label{eq:integral-symbol-is-normalized-comparison}
 h^2_F|_{\KTwo(F)[p^\infty]}=\Theta_F.
\end{equation}
\end{proposition}

\begin{proof}
Tate constructs the unique homomorphism~\eqref{eq:integral-cup-product-symbol} from the continuous Kummer map; see \cite[Theorem~3.1]{TateContinuous}.  Its reduction modulo $p^N$ is the finite-coefficient cup-product Galois symbol used above \cite[Introduction]{GilleLadic}.

Fix $N$ and $y$.  By the surjectivity of Levine's finite-coefficient Chern class $c^N_{2,1}$ \cite[Theorem~4.12]{LevineIndecomposable}, choose $z\in K_3(F;\Z/p^N)$ with $c^N_{2,1}(z)=y$.  Put $\alpha=\partial^K_N(z)$, so that $\varpi_N(y)=\alpha$ by~\eqref{eq:weight-two-universal-coefficient}.  The integral Chern--Bockstein square gives
\begin{equation}\label{eq:integral-chern-bockstein}
 \beta_N(y)=\beta_N\bigl(c^N_{2,1}(z)\bigr)=c_{2,2}(\alpha),
\end{equation}
where $c_{2,2}:\KTwo(F)\to H^2_{\mathrm{cont}}(F,\Zp(2))$ is the integral Chern class; see \cite[\S1.12 and p.~340]{LevineIndecomposable}.  The integral Chern-class product formula and the Kummer normalization $c_{1,1}=h^1_F$ give
\[
 c_{2,2}(\{a,b\})=-c_{1,1}(a)\smile c_{1,1}(b)
 =-h^1_F(a)\smile h^1_F(b)=-h^2_F(\{a,b\});
\]
see \cite[\S1.12 and p.~330]{LevineIndecomposable}.  By linearity and Matsumoto's presentation, $c_{2,2}=-h^2_F$ on all of $\KTwo(F)$.  Substitution into~\eqref{eq:integral-chern-bockstein} proves~\eqref{eq:integral-galois-bockstein} for every field $F$ of characteristic different from $p$ and every exponent $N$.

Now let $\alpha\in\KTwo(F)[p^N]$.  By the surjectivity in~\eqref{eq:weight-two}, choose $y\in H^1(F,\mu_{p^N}^{\otimes2})$ with $\varpi_N(y)=\alpha$.  The construction in Theorem~\ref{thm:arbitrary-field-k2-comparison}, together with $\delta\circ j_N=\beta_N$, gives
\[
 \Theta_F^\circ(\alpha)=\delta(j_N(y))=\beta_N(y)
 =-h^2_F(\alpha),
\]
where the last equality is~\eqref{eq:integral-galois-bockstein}.  Since $\Theta_F=-\Theta_F^\circ$, this proves~\eqref{eq:integral-symbol-is-normalized-comparison}.  No comparison after applying $c_F$ is used in this argument.
\end{proof}

\begin{remark}\label{rem:torsion-versus-derived-limit}
Theorem~\ref{thm:arbitrary-field-k2-comparison} concerns the $p$-primary torsion subgroup of $H^2_{\mathrm{cont}}(F,\Zp(2))$.  It does not assert that the whole continuous cohomology group is torsion, and it does not imply that the derived-limit kernel in~\eqref{eq:continuous-etale-sequence} is torsion.  Proposition~\ref{prop:continuous-to-finite-galois-symbol} is a comparison on this torsion subgroup only.
\end{remark}
\section{An explicit obstruction for \texorpdfstring{$\Frac(\Zp[[x]])$}{Frac(Zp[[x]])}}\label{sec:explicit}

Fix an odd prime $p$, and put
\[
 S=\Zp[[x]],\qquad K=\Frac(S),\qquad t=1+x.
\]
For $n\geq1$, let
\[
 f_n=\Phi_{p^n}(t),\qquad d_n=p^{n-1}(p-1),\qquad
 \mathfrak q_n=(f_n).
\]
The cyclotomic polynomial is denoted by $\Phi_m$.

\subsection{Horizontal cyclotomic primes}

\begin{lemma}\label{lem:horizontal-primes}
For every $n\geq1$, the polynomial $f_n$ is Eisenstein and satisfies
\begin{equation}\label{eq:fn-mod-p}
 f_n(x)\equiv x^{d_n}\pmod p.
\end{equation}
The ideal $\mathfrak q_n$ is a height-one prime of $S$, the local ring $S_{\mathfrak q_n}$ is a discrete valuation ring, and its residue field is
\begin{equation}\label{eq:residue-field}
 L_n:=\kappa(\mathfrak q_n)\cong\Qp(\zeta_{p^n}).
\end{equation}
Under this identification, the image of $t$ is a primitive $p^n$th root of unity $\zeta_{p^n}$.  Moreover, $f_n$ is a unit at $\mathfrak q_m$ whenever $m\neq n$.
\end{lemma}

\begin{proof}
The formula
\[
 f_n(x)=\frac{(1+x)^{p^n}-1}{(1+x)^{p^{n-1}}-1}
\]
shows that $f_n$ is monic of degree $d_n$ and that $f_n(0)=p$.  Reducing the same formula modulo $p$ gives
\[
 f_n(x)\equiv
 \frac{((1+x)^{p^{n-1}}-1)^p}{(1+x)^{p^{n-1}}-1}
 \equiv x^{p^{n-1}(p-1)}\pmod p.
\]
Thus every nonleading coefficient is divisible by $p$, while the constant coefficient is not divisible by $p^2$.  This proves the Eisenstein property and~\eqref{eq:fn-mod-p}.

The ring $S$ is regular local, hence a unique factorization domain; see \cite[Section~20]{Matsumura}.  Since $f_n$ is distinguished, Weierstrass division in $\Zp[[x]]$ gives
\[
 S/(f_n)\cong\Zp[x]/(f_n)\cong\Zp[\zeta_{p^n}],
\]
where the last map sends $x$ to $\zeta_{p^n}-1$.  This quotient is a domain, so $\mathfrak q_n$ is prime.  It has height one because it is generated by one nonzero element in the two-dimensional regular local ring $S$.  Localization at a height-one prime of this regular ring gives a discrete valuation ring.  Taking fraction fields in the displayed quotient proves~\eqref{eq:residue-field}, and $t=1+x$ maps to $\zeta_{p^n}$.

Finally, $t$ maps to $\zeta_{p^m}$ in $\kappa(\mathfrak q_m)$.  If $m\neq n$, then $\Phi_{p^n}(\zeta_{p^m})\neq0$, so $f_n\notin\mathfrak q_m$ and $f_n$ is a unit in $S_{\mathfrak q_m}$.
\end{proof}

\begin{lemma}\label{lem:p-primary-roots}
The $p$-primary torsion subgroup of $L_n^\times$ is $\mu_{p^n}$, generated by the image of $t$.
\end{lemma}

\begin{proof}
The field $L_n$ contains $\mu_{p^n}$ by Lemma~\ref{lem:horizontal-primes}.  If it contained a primitive $p^r$th root of unity for some $r>n$, it would contain $\Qp(\zeta_{p^r})$.  The standard degree formula for local cyclotomic fields \cite[Chapter~2]{Washington} makes this impossible because
\[
 [\Qp(\zeta_{p^r}):\Qp]=p^{r-1}(p-1)
 >p^{n-1}(p-1)=[L_n:\Qp].
\]
Every $p$-power root of unity in $L_n$ therefore belongs to $\mu_{p^n}$.
\end{proof}

\subsection{Cyclotomic symbols and their residues}

\begin{proposition}\label{prop:alpha-order}
Define
\[
 \alpha_n=\{t,f_n\}\in\KTwo(K).
\]
Then $p^n\alpha_n=0$.  With $\partial_m$ denoting the tame symbol at $\mathfrak q_m$,
\begin{equation}\label{eq:diagonal-residues}
 \partial_m(\alpha_n)=
 \begin{cases}
  \zeta_{p^n},&m=n,\\
  1,&m\neq n.
 \end{cases}
\end{equation}
Consequently, $\alpha_n$ has exact order $p^n$.
\end{proposition}

\begin{proof}
The Steinberg relation applied to $t^{p^n}$ gives
\[
 0=\{t^{p^n},1-t^{p^n}\}=p^n\{t,1-t^{p^n}\}.
\]
The same relation at $n-1$ gives
$p^{n-1}\{t,1-t^{p^{n-1}}\}=0$.  Since
$1-t^{p^n}=(1-t^{p^{n-1}})f_n$, bimultiplicativity yields
\[
 p^n\{t,f_n\}
 =p^n\{t,1-t^{p^n}\}-p\bigl(p^{n-1}\{t,1-t^{p^{n-1}}\}\bigr)=0.
\]
This is the prime-power case of Browkin's cyclotomic torsion theorem \cite{Browkin}.

At $\mathfrak q_n$, the element $f_n$ has valuation one and $t$ is a unit, so~\eqref{eq:tame-definition} gives $\partial_n(\alpha_n)=\zeta_{p^n}$.  At $\mathfrak q_m$ with $m\neq n$, both $t$ and $f_n$ are units by Lemma~\ref{lem:horizontal-primes}, so the tame symbol is $1$.  Since $\zeta_{p^n}$ has order $p^n$, the residue homomorphism forces the order of $\alpha_n$ to be divisible by $p^n$; the torsion identity gives the reverse divisibility.
\end{proof}

\begin{lemma}\label{lem:finite-support}
Every class $a\in\KTwo(K)$ has finite tame-symbol support: there are only finitely many height-one primes $\mathfrak q$ of $S$ for which $\partial_{\mathfrak q}(a)\neq1$.
\end{lemma}

\begin{proof}
The presentation of $\KTwo(K)$ expresses $a$ as a finite sum of Steinberg symbols $\{a_j,b_j\}$.  Because $S$ is a unique factorization domain, each nonzero element of $K$ has a finite numerator-and-denominator factorization into irreducible elements of $S$, up to units.  Let $\mathcal P$ be the finite union of the height-one primes occurring in these factorizations for all $a_j$ and $b_j$.  If $\mathfrak q\notin\mathcal P$, every $a_j$ and $b_j$ is a unit in $S_{\mathfrak q}$, and~\eqref{eq:tame-definition} gives $\partial_{\mathfrak q}\{a_j,b_j\}=1$.  The support of $a$ is therefore contained in $\mathcal P$.
\end{proof}

\subsection{The Roos equations}

\begin{theorem}\label{thm:k2-lim1-nonzero}
For $K=\Frac(\Zp[[x]])$,
\begin{equation}\label{eq:k2-lim1-nonzero}
 \LimOne_n(\KTwo(K)[p^n],p)\neq0.
\end{equation}
More precisely, the diagonal system $(\alpha_n)$ does not lie in the image of the Roos operator.
\end{theorem}

\begin{proof}
Write $A=\KTwo(K)$, and suppose that elements $a_n\in A[p^n]$ satisfy
\begin{equation}\label{eq:roos-alpha}
 a_n-pa_{n+1}=\alpha_n\qquad(n\geq1).
\end{equation}
Induction on $N$ gives
\begin{equation}\label{eq:roos-iteration}
 a_1=\sum_{n=1}^{N}p^{n-1}\alpha_n+p^N a_{N+1}.
\end{equation}
Apply $\partial_N$ to~\eqref{eq:roos-iteration}.  Proposition~\ref{prop:alpha-order} shows that the terms with $n<N$ have residue $1$, while the term $n=N$ has residue
\[
 \zeta_{p^N}^{p^{N-1}}=\zeta_p\neq1.
\]
Since $a_{N+1}$ is killed by $p^{N+1}$, its residue is a $p$-power root of unity in $L_N^\times$.  By Lemma~\ref{lem:p-primary-roots}, it lies in $\mu_{p^N}$ and is therefore killed by $p^N$.  The tail in~\eqref{eq:roos-iteration} consequently has residue $1$.  Hence
\[
 \partial_N(a_1)=\zeta_p\neq1\qquad\text{for every }N\geq1.
\]
Thus $a_1$ has nontrivial tame-symbol residue at infinitely many primes $\mathfrak q_N$, contrary to Lemma~\ref{lem:finite-support}.  No solution of~\eqref{eq:roos-alpha} exists.  By the definition of $\LimOne$ as the cokernel of~\eqref{eq:roos-operator}, this proves~\eqref{eq:k2-lim1-nonzero}.
\end{proof}

The next statement records the group-theoretic source of the diagonal system.  Let $T=\KTwo(K)[p^\infty]$, and let $T_{\mathrm{div}}$ be its maximal divisible subgroup.

\begin{theorem}\label{thm:reduced-split}
The combined tame symbols induce a split surjection
\begin{equation}\label{eq:reduced-split}
 \overline\rho:T/T_{\mathrm{div}}\twoheadrightarrow
 B:=\bigoplus_{n\geq1}\Z/p^n\Z.
\end{equation}
The class of $\alpha_n$ maps to the standard generator of the $n$th summand.  Thus $B$ is a direct summand of $T/T_{\mathrm{div}}$.
\end{theorem}

\begin{proof}
For $a\in T$, Lemma~\ref{lem:finite-support} shows that only finitely many residues $\partial_n(a)$ are nontrivial.  Since $a$ is $p$-primary torsion, Lemma~\ref{lem:p-primary-roots} identifies $\partial_n(a)$ with an element of $\mu_{p^n}\cong\Z/p^n\Z$.  The combined residue map therefore lands in the direct sum $B$.  A homomorphism from a divisible group to a finite group is zero, because its image is both divisible and finite.  Each $\partial_n$ consequently kills $T_{\mathrm{div}}$, and the induced map $\overline\rho$ is well defined.

By~\eqref{eq:diagonal-residues}, $\overline\rho(\alpha_n+T_{\mathrm{div}})$ is the standard generator $e_n$.  Since $\alpha_n$ has order exactly $p^n$, the assignment $e_n\mapsto\alpha_n+T_{\mathrm{div}}$ defines a homomorphism $B\to T/T_{\mathrm{div}}$.  It is a section of $\overline\rho$, proving the split surjection and the direct-summand assertion.
\end{proof}

\subsection{Passage to continuous Galois cohomology}

\begin{theorem}\label{thm:main-cohomology}
For every odd prime $p$ and $K=\Frac(\Zp[[x]])$,
\begin{equation}\label{eq:main-cohomology}
 \LimOne_n H^1(K,\mu_{p^n}^{\otimes2})\neq0,
\end{equation}
where the transition maps are induced by
$\mu_{p^{n+1}}^{\otimes2}\to\mu_{p^n}^{\otimes2}$, $\zeta\mapsto\zeta^p$.
\end{theorem}

\begin{proof}
Put $H_n=H^1(K,\mu_{p^n}^{\otimes2})$ and $A_n=\KTwo(K)[p^n]$.  The natural exact sequences~\eqref{eq:weight-two} form a short exact sequence of countable inverse systems
\[
 0\to(K_3^{\mathrm{ind}}(K)/p^n)\to(H_n)\to(A_n)\to0.
\]
On the left, the transition maps are the natural quotients and hence surjective; on the right, they are multiplication by $p$.  The first derived limit of the left tower therefore vanishes by Mittag--Leffler.  The six-term sequence for countable inverse systems from Section~\ref{sec:preliminaries} gives an isomorphism
\[
 \LimOne_n H_n\cong\LimOne_n(A_n,p).
\]
Theorem~\ref{thm:k2-lim1-nonzero} shows that the right-hand side is nonzero.
\end{proof}

\begin{corollary}\label{cor:main-ext}
Let $\Lambda=\Q_p/\Z_p(2)$ and $D_K=H^1(K,\Lambda)$.  Then
\[
 \LimOne_n(D_K[p^n],p)\neq0,
\]
and the natural map
\[
 \ExtZ(\Q_p/\Z_p,D_K)\longrightarrow\widehat D_K
\]
has nonzero kernel.  In particular, the tower $(D_K[p^n],p)$ is not Mittag--Leffler.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:galois-lim1-criterion} identifies $\LimOne_n(D_K[p^n],p)$ with the group proved nonzero in Theorem~\ref{thm:main-cohomology}.  The statement about the completion map follows from the exact sequence~\eqref{eq:ext-completion}.  Nonvanishing of $\LimOne$ excludes the Mittag--Leffler condition by its vanishing criterion.
\end{proof}
\section{A general Frobenius-family criterion}\label{sec:general-frobenius}

The argument of Section~\ref{sec:explicit} depends on a short list of arithmetic properties.  The following definition isolates them.

\begin{definition}\label{def:cyclotomic-frobenius-datum}
Let $p$ be an odd prime.  A \emph{cyclotomic Frobenius datum} is a quadruple $(A,\varphi,t,d)$ consisting of:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
 \item a $p$-torsionfree regular unique factorization domain $A$ and a Frobenius lift $\varphi:A\to A$;
 \item elements $t\in A^\times$ and $d\in A\setminus\{0\}$;
\end{enumerate}
such that, for $f_n=\varphi^{n-1}(d)$ and $\mathfrak q_n=(f_n)$, the following conditions hold for all $n\geq1$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $\mathfrak q_n$ is a height-one prime, and both $t$ and $f_i$ for $i\neq n$ are units in $A_{\mathfrak q_n}$;
 \item the image of $t$ in $L_n=\kappa(\mathfrak q_n)$ is a primitive $p^n$th root of unity, and the $p$-primary torsion subgroup of $L_n^\times$ is exactly $\mu_{p^n}$;
 \item in $K=\Frac(A)$,
 \begin{equation}\label{eq:general-factorization}
  f_n=\frac{1-t^{p^n}}{1-t^{p^{n-1}}}.
 \end{equation}
\end{enumerate}
\end{definition}

Condition~(a) includes $v_{\mathfrak q_n}(f_n)=1$.  Condition~(c) is used only to prove the torsion bound for the symbols below.

\begin{proposition}\label{prop:general-alpha}
Let $(A,\varphi,t,d)$ be a cyclotomic Frobenius datum, and put
\[
 \alpha_n=\{t,f_n\}\in\KTwo(K).
\]
Then $p^n\alpha_n=0$, the class $\alpha_n$ has exact order $p^n$, and
\begin{equation}\label{eq:general-diagonal}
 \partial_{\mathfrak q_m}(\alpha_n)=
 \begin{cases}
  t\bmod\mathfrak q_n,&m=n,\\
  1,&m\neq n.
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Equation~\eqref{eq:general-factorization} gives
$1-t^{p^n}=(1-t^{p^{n-1}})f_n$.  The Steinberg relations for $t^{p^n}$ and $t^{p^{n-1}}$ therefore yield
\[
 p^n\{t,f_n\}
 =p^n\{t,1-t^{p^n}\}-p\bigl(p^{n-1}\{t,1-t^{p^{n-1}}\}\bigr)=0,
\]
exactly as in Proposition~\ref{prop:alpha-order}.  The tame-symbol formula follows from Definition~\ref{def:cyclotomic-frobenius-datum}(a) and~\eqref{eq:tame-definition}.  Since the diagonal residue has order $p^n$ by Definition~\ref{def:cyclotomic-frobenius-datum}(b), the order of $\alpha_n$ is exactly $p^n$.
\end{proof}

\begin{proposition}\label{prop:general-galois-residue}
Let $(A,\varphi,t,d)$ be a cyclotomic Frobenius datum, and put $\zeta_n=t\bmod\mathfrak q_n\in L_n^\times$.  For every $r\geq1$, let
\[
 h^2_{K,p^r}:\KTwo(K)/p^r\KTwo(K)\longrightarrow H^2(K,\mu_{p^r}^{\otimes2}),
 \qquad
 h^1_{L_n,p^r}:L_n^\times/(L_n^\times)^{p^r}\longrightarrow H^1(L_n,\mu_{p^r})
\]
denote respectively the Galois symbol and the Kummer map.  If $\partial_{\mathfrak q_n,r}^{\mathrm{\acute et}}$ is the étale residue at $\mathfrak q_n$, then the diagram
\begin{equation}\label{eq:galois-tame-compatibility}
 \begin{CD}
  \KTwo(K)/p^r\KTwo(K) @>{\partial_{\mathfrak q_n}}>> L_n^\times/(L_n^\times)^{p^r}\\
  @V{h^2_{K,p^r}}VV @VV{h^1_{L_n,p^r}}V\\
  H^2(K,\mu_{p^r}^{\otimes2}) @>{\partial_{\mathfrak q_n,r}^{\mathrm{\acute et}}}>>
  H^1(L_n,\mu_{p^r})
 \end{CD}
\end{equation}
commutes.  Consequently, writing $\bar\alpha_n$ for the image of $\alpha_n$ modulo $p^r$,
\begin{equation}\label{eq:general-etale-diagonal}
 \partial_{\mathfrak q_m,r}^{\mathrm{\acute et}}\bigl(h^2_{K,p^r}(\bar\alpha_n)\bigr)=
 \begin{cases}
  h^1_{L_n,p^r}(\bar\zeta_n)\neq0,&m=n,\\
  0,&m\neq n.
 \end{cases}
\end{equation}
In particular, $h^2_{K,p^r}(\bar\alpha_n)\neq0$ and $\alpha_n\notin p^r\KTwo(K)$ for every $n,r\geq1$.
\end{proposition}

\begin{proof}
Multiplication by $p$ is injective on $A$, so $p\neq0$ in the field $K$ and $p^r$ is invertible there.  The commutative square is the compatibility between the tame symbol and the residue in Galois cohomology \cite[Proposition~7.5.1 and Remark~7.5.2]{GilleSzamuely}; its degree-two tame-symbol convention agrees with~\eqref{eq:tame-definition}.  Equation~\eqref{eq:general-etale-diagonal}, apart from the nonvanishing assertion, follows by substituting~\eqref{eq:general-diagonal}.

It remains to prove that $\bar\zeta_n$ is not a $p^r$th power in $L_n^\times$.  Suppose $\zeta_n=y^{p^r}$.  Since $\zeta_n$ has exact order $p^n$, the element $y$ satisfies $y^{p^{n+r}}=1$ and $y^{p^{n+r-1}}=\zeta_n^{p^{n-1}}\neq1$.  Thus $y$ is a primitive $p^{n+r}$th root of unity, contradicting Definition~\ref{def:cyclotomic-frobenius-datum}(b), which limits the $p$-primary roots of unity in $L_n$ to $\mu_{p^n}$.  Kummer theory identifies the kernel of $h^1_{L_n,p^r}$ with $(L_n^\times)^{p^r}$, proving the nonvanishing.  The final assertion follows because a class in $p^r\KTwo(K)$ has zero image in $\KTwo(K)/p^r\KTwo(K)$.
\end{proof}

\begin{corollary}\label{cor:inverse-limit-galois-symbols}
For every cyclotomic Frobenius datum, define
\[
 \mathfrak a_n=\bigl(h^2_{K,p^r}(\bar\alpha_n)\bigr)_{r\geq1}
 \in\Lim_r H^2(K,\mu_{p^r}^{\otimes2}),
 \qquad
 \kappa_n=\bigl(h^1_{L_n,p^r}(\bar\zeta_n)\bigr)_{r\geq1}
 \in\Lim_r H^1(L_n,\mu_{p^r}).
\]
Then $\mathfrak a_n$ and $\kappa_n$ have exact order $p^n$, and the diagonal residue formula persists after taking inverse limits over $r$.  Moreover, the assignment $(a_n)\mapsto\sum_n a_n\mathfrak a_n$ defines an injective homomorphism
\begin{equation}\label{eq:inverse-limit-explicit-torsion}
 \bigoplus_{n\geq1}\Z/p^n\Z
 \lhook\joinrel\longrightarrow
 \left(\Lim_r H^2(K,\mu_{p^r}^{\otimes2})\right)\{p\}.
\end{equation}
\end{corollary}

\begin{proof}
Naturality of the Galois symbol and the Kummer map with respect to the coefficient reductions $\mu_{p^{r+1}}\to\mu_{p^r}$ shows that the displayed sequences are compatible.  Proposition~\ref{prop:general-alpha} gives $p^n\mathfrak a_n=0$ and $p^n\kappa_n=0$.  Proposition~\ref{prop:general-galois-residue} proves that the $r$th component of $\kappa_n$ is nonzero for every $r$.  Its $r=n$ component is not killed by $p^{n-1}$: otherwise $\zeta_n^{p^{n-1}}=y^{p^n}$ for some $y\in L_n^\times$, and $y$ would be a primitive $p^{n+1}$th root of unity, contrary to Definition~\ref{def:cyclotomic-frobenius-datum}(b).  Thus $\kappa_n$ has exact order $p^n$.  The diagonal residue formula at level $n$ likewise shows that $p^{n-1}\mathfrak a_n\neq0$, so $\mathfrak a_n$ has exact order $p^n$.

If a finitely supported family $(a_n)\in\bigoplus_n\Z/p^n\Z$ satisfies $\sum_n a_n\mathfrak a_n=0$, apply the residue at $\mathfrak q_N$ and then project to the $N$th coefficient level.  All terms with $n\neq N$ vanish by~\eqref{eq:general-etale-diagonal}, leaving $a_N$ times the $N$th component of $\kappa_N$.  That component has exact order $p^N$ by the preceding paragraph, so $a_N=0$.  This holds for every $N$, proving injectivity.
\end{proof}

\begin{corollary}\label{cor:canonical-continuous-lifts}
Let $\Theta_K$ be the normalized isomorphism of Proposition~\ref{prop:continuous-to-finite-galois-symbol}, and put
\[
 \widetilde{\mathfrak a}_n=\Theta_K(\alpha_n)
 \in H^2_{\mathrm{cont}}(K,\Zp(2))\{p\}.
\]
Then $\widetilde{\mathfrak a}_n$ has exact order $p^n$, its image under the canonical map to $\Lim_rH^2(K,\mu_{p^r}^{\otimes2})$ is $\mathfrak a_n$, and the homomorphism
\begin{equation}\label{eq:continuous-explicit-torsion}
 \bigoplus_{n\geq1}\Z/p^n\Z
 \longrightarrow H^2_{\mathrm{cont}}(K,\Zp(2))\{p\},
 \qquad (a_n)\longmapsto\sum_n a_n\widetilde{\mathfrak a}_n
\end{equation}
is injective.  Consequently, the comparison map in Corollary~\ref{cor:continuous-etale-kernel} is injective on the image of~\eqref{eq:continuous-explicit-torsion}; in particular, its nonzero kernel meets that explicit subgroup trivially.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:continuous-to-finite-galois-symbol} and the definition of $\mathfrak a_n$ give the stated image under the canonical comparison map.  Since $\Theta_K$ is an isomorphism and $\alpha_n$ has exact order $p^n$, so does $\widetilde{\mathfrak a}_n$.  Injectivity follows by applying the comparison map and using Corollary~\ref{cor:inverse-limit-galois-symbols}.  The final assertion is immediate from this injectivity and the identification of the kernel in Corollary~\ref{cor:continuous-etale-kernel}.
\end{proof}

\begin{remark}\label{rem:etale-not-prismatic}
Proposition~\ref{prop:general-galois-residue} and Corollaries~\ref{cor:inverse-limit-galois-symbols} and~\ref{cor:canonical-continuous-lifts} concern classical Galois and continuous étale cohomology.  They do not by themselves identify the degree-one weight-two maps $\varpi_r$ in~\eqref{eq:weight-two} with Galois symbols or construct a prismatic realization of the Frobenius symbols.  A finite-coefficient syntomic realization on Zariski-open models is constructed separately in Proposition~\ref{prop:qdr-syntomic-realization}.  In particular, the explicit torsion subgroup in~\eqref{eq:inverse-limit-explicit-torsion} is separate from the nonzero $\LimOne$-kernel in Corollary~\ref{cor:continuous-etale-kernel}.
\end{remark}

\begin{lemma}\label{lem:general-finite-support}
If $A$ is a unique factorization domain and $K=\Frac(A)$, every class in $\KTwo(K)$ has nontrivial tame-symbol residue at only finitely many height-one primes of $A$.
\end{lemma}

\begin{proof}
Write the class as a finite sum of symbols $\{a_j,b_j\}$.  Each $a_j$ and $b_j$ has a finite numerator-and-denominator factorization into irreducible elements of $A$.  Away from the finite union of the corresponding height-one primes, every entry is a unit, and~\eqref{eq:tame-definition} gives trivial residue.
\end{proof}

\begin{theorem}\label{thm:general-roos}
For every cyclotomic Frobenius datum $(A,\varphi,t,d)$ with $K=\Frac(A)$,
\begin{equation}\label{eq:general-roos}
 \LimOne_n(\KTwo(K)[p^n],p)\neq0.
\end{equation}
More precisely, the diagonal system $(\alpha_n)$ of Proposition~\ref{prop:general-alpha} is not in the image of the Roos operator.
\end{theorem}

\begin{proof}
Suppose $a_n\in\KTwo(K)[p^n]$ satisfy
$a_n-pa_{n+1}=\alpha_n$.  Iteration gives
\begin{equation}\label{eq:general-iteration}
 a_1=\sum_{n=1}^{N}p^{n-1}\alpha_n+p^Na_{N+1}.
\end{equation}
Apply $\partial_{\mathfrak q_N}$.  Proposition~\ref{prop:general-alpha} makes every term with $n<N$ trivial and gives residue $(t\bmod\mathfrak q_N)^{p^{N-1}}$ for $n=N$.  This residue is a primitive $p$th root of unity and hence nontrivial.

The element $a_{N+1}$ is killed by $p^{N+1}$, so its residue in $L_N^\times$ is a $p$-power root of unity.  Definition~\ref{def:cyclotomic-frobenius-datum}(b) places it in $\mu_{p^N}$, and multiplication by $p^N$ therefore kills it.  The tail in~\eqref{eq:general-iteration} has trivial residue.  Consequently $\partial_{\mathfrak q_N}(a_1)\neq1$ for every $N$, contradicting Lemma~\ref{lem:general-finite-support}.  The Roos equations cannot be solved, which proves~\eqref{eq:general-roos}.
\end{proof}

\begin{corollary}\label{cor:general-cohomology}
Under the hypotheses of Theorem~\ref{thm:general-roos},
\begin{equation}\label{eq:general-cohomology}
 \LimOne_n H^1(K,\mu_{p^n}^{\otimes2})\neq0.
\end{equation}
Moreover, if $T=\KTwo(K)[p^\infty]$ and $T_{\mathrm{div}}$ is its maximal divisible subgroup, the combined tame symbols induce a split surjection
\begin{equation}\label{eq:general-split}
 T/T_{\mathrm{div}}\twoheadrightarrow\bigoplus_{n\geq1}\Z/p^n\Z.
\end{equation}
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:reduced-split} uses only finite support, the diagonal residue formula, the exact order of $\alpha_n$, and the description of the $p$-primary roots of unity in $L_n^\times$.  Proposition~\ref{prop:general-alpha}, Lemma~\ref{lem:general-finite-support}, and Definition~\ref{def:cyclotomic-frobenius-datum}(b) supply these inputs and prove~\eqref{eq:general-split}.

For the cohomological assertion, set $H_n=H^1(K,\mu_{p^n}^{\otimes2})$ and $A_n=\KTwo(K)[p^n]$.  The sequences~\eqref{eq:weight-two} give a short exact sequence of inverse systems
\[
 0\to(K_3^{\mathrm{ind}}(K)/p^n)\to(H_n)\to(A_n)\to0.
\]
The left transition maps are surjective quotients, so its $\LimOne$ vanishes.  The six-term derived-limit sequence therefore identifies $\LimOne_nH_n$ with $\LimOne_n(A_n,p)$, which is nonzero by Theorem~\ref{thm:general-roos}.
\end{proof}

\begin{corollary}\label{cor:continuous-etale-kernel}
For every cyclotomic Frobenius datum $(A,\varphi,t,d)$ with $K=\Frac(A)$, the canonical comparison map in continuous \'etale cohomology has nonzero kernel:
\begin{equation}\label{eq:continuous-etale-kernel}
 \ker\!\left(
 H^2_{\mathrm{cont}}(K,\Zp(2))
 \longrightarrow\Lim_n H^2(K,\mu_{p^n}^{\otimes2})
 \right)\neq0.
\end{equation}
In particular, this holds for $K=\Frac(\Zp[[x]])$ and the $q$-de Rham Frobenius datum of Proposition~\ref{prop:qdr-is-datum}.
\end{corollary}

\begin{proof}
Definition~\ref{def:cyclotomic-frobenius-datum}(i) requires multiplication by $p$ to be injective on $A$; hence $p\neq0$ in $K$, so $K$ has characteristic different from $p$.  Proposition~\ref{prop:continuous-etale-sequence} with $i=2$ identifies the kernel in~\eqref{eq:continuous-etale-kernel} with
$\LimOne_nH^1(K,\mu_{p^n}^{\otimes2})$.
Corollary~\ref{cor:general-cohomology} proves that this group is nonzero.  The final assertion follows from Proposition~\ref{prop:qdr-is-datum}.
\end{proof}

\begin{corollary}\label{cor:continuous-torsion-split}
For every cyclotomic Frobenius datum $(A,\varphi,t,d)$ with $K=\Frac(A)$, the weight-two comparison map is an isomorphism
\begin{equation}\label{eq:datum-continuous-torsion}
 \KTwo(K)[p^\infty]
 \xrightarrow{\;\simeq\;}H^2_{\mathrm{cont}}(K,\Zp(2))\{p\}.
\end{equation}
If $H_{\mathrm{div}}$ denotes the maximal divisible subgroup of the right-hand side, there is a split surjection
\begin{equation}\label{eq:continuous-torsion-split}
 H^2_{\mathrm{cont}}(K,\Zp(2))\{p\}/H_{\mathrm{div}}
 \twoheadrightarrow\bigoplus_{n\geq1}\Z/p^n\Z.
\end{equation}
\end{corollary}

\begin{proof}
Multiplication by $p$ is injective on $A$ by Definition~\ref{def:cyclotomic-frobenius-datum}(i), so $K$ has characteristic different from $p$.  Theorem~\ref{thm:arbitrary-field-k2-comparison} gives~\eqref{eq:datum-continuous-torsion}.  Under this isomorphism, $T_{\mathrm{div}}$ corresponds to $H_{\mathrm{div}}$, and~\eqref{eq:continuous-torsion-split} follows from the split surjection~\eqref{eq:general-split}.
\end{proof}

\begin{proposition}\label{prop:qdr-is-datum}
Let $A=\Zp[[x]]$, let $\varphi(1+x)=(1+x)^p$, and put
\[
 t=1+x,\qquad d=[p]_{1+x}=\Phi_p(1+x).
\]
Then $(A,\varphi,t,d)$ is a cyclotomic Frobenius datum.  Thus Theorem~\ref{thm:k2-lim1-nonzero} and Theorem~\ref{thm:main-cohomology} are the $q$-de Rham special cases of Theorem~\ref{thm:general-roos} and Corollary~\ref{cor:general-cohomology}.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:delta-on-power-series} shows that $\varphi$ is a Frobenius lift, and Theorem~\ref{thm:q-de-rham-prism} identifies $\varphi^{n-1}(d)$ with $\Phi_{p^n}(1+x)$.  Lemma~\ref{lem:horizontal-primes} proves the prime and unitarity conditions, while Lemma~\ref{lem:p-primary-roots} proves the residue-field condition.  Finally,
\[
 \Phi_{p^n}(t)=\frac{t^{p^n}-1}{t^{p^{n-1}}-1}
 =\frac{1-t^{p^n}}{1-t^{p^{n-1}}},
\]
which is~\eqref{eq:general-factorization}.
\end{proof}

\subsection{Unramified families with arbitrary perfect residue field}

The general criterion supplies examples over every ring of Witt vectors of a perfect field.  The following ramification calculation is the input needed to verify the roots-of-unity condition.

\begin{lemma}\label{lem:unramified-cyclotomic-roots}
Let $k$ be a perfect field of characteristic $p$, put $\mathcal O=W(k)$ and $E=\Frac(\mathcal O)$, and let $\zeta_{p^n}$ be a primitive $p^n$th root of unity.  Then the $p$-primary torsion subgroup of $E(\zeta_{p^n})^\times$ is exactly $\mu_{p^n}$.
\end{lemma}

\begin{proof}
The polynomial $\Phi_{p^n}(1+X)$ is Eisenstein at $p$ over the complete discrete valuation ring $\mathcal O$.  Consequently $L=E(\zeta_{p^n})$ is totally ramified of degree $\varphi(p^n)$ over $E$, and $\zeta_{p^n}-1$ is a uniformizer; see \cite[Chapters~I--II]{SerreLocalFields}.  Normalize the valuation $v$ on $L$ by $v(p)=1$.  Total ramification gives
\[
 v(L^\times)=\frac{1}{\varphi(p^n)}\Z.
\]
Suppose that $L$ contains a root of unity $\zeta$ of exact order $p^m$ with $m>n$.  Over $\Qp(\zeta)$, the valuation of $\zeta-1$, normalized by $v(p)=1$, is $1/\varphi(p^m)$.  The same formula holds after restriction of $v$, so
\[
 \frac1{\varphi(p^m)}\in v(L^\times)
 =\frac1{\varphi(p^n)}\Z.
\]
But $\varphi(p^m)=p^{m-n}\varphi(p^n)$, so this would imply that $p^{-(m-n)}$ is an integer.  This contradiction proves that $m\leq n$, and every such root of unity belongs to $\mu_{p^n}$.
\end{proof}

\begin{proposition}\label{prop:witt-base-families}
Let $k$ be a perfect field of characteristic $p$, and let $\sigma$ be the Witt-vector Frobenius on $W(k)$.  On $A_k=W(k)[[x]]$, define $\varphi_k$ by
\begin{equation}\label{eq:witt-base-frobenius}
 \varphi_k\!\left(\sum_{i\geq0}a_ix^i\right)
 =\sum_{i\geq0}\sigma(a_i)u^i,
 \qquad u=(1+x)^p-1.
\end{equation}
Put $q=1+x$ and $d=\Phi_p(q)$.  Then $(A_k,\varphi_k,q,d)$ is a cyclotomic Frobenius datum.  Its successive orbit elements and residue fields are
\begin{equation}\label{eq:witt-base-residue-fields}
 f_n=\Phi_{p^n}(q),
 \qquad
 L_{n,k}\cong E(\zeta_{p^n}),
 \qquad E=\Frac(W(k)).
\end{equation}
For $k=\Fp$, this is the $q$-de Rham datum of Proposition~\ref{prop:qdr-is-datum}.
\end{proposition}

\begin{proof}
Since $u\in(x)$, the $x$-adic completeness of $A_k$ makes~\eqref{eq:witt-base-frobenius} a well-defined ring endomorphism.  The Witt Frobenius reduces to absolute Frobenius on $W(k)/pW(k)=k$ \cite{HesselholtWitt}.  Together with $u\equiv x^p\pmod p$, this proves $\varphi_k(a)\equiv a^p\pmod p$ for every $a\in A_k$.  Moreover $A_k$ is a two-dimensional regular local ring, hence a unique factorization domain, and is $p$-torsionfree.  Because $\sigma$ fixes the coefficients of $d$, induction gives
\[
 \varphi_k^{n-1}(d)=\Phi_{p^n}(q).
\]

The polynomial $f_n=\Phi_{p^n}(1+x)$ is distinguished and Eisenstein at $p$.  Weierstrass division and the substitution $x\mapsto\zeta_{p^n}-1$ give isomorphisms
\[
 A_k/(f_n)\cong W(k)[x]/(f_n)
 \cong W(k)[\zeta_{p^n}].
\]
Thus $\mathfrak q_n=(f_n)$ is a height-one prime with residue field $E(\zeta_{p^n})$, and the image of $q$ is $\zeta_{p^n}$.  If $i<n$, then $f_i(\zeta_{p^n}-1)\neq0$ because $\zeta_{p^n}$ is not a root of $\Phi_{p^i}$.  If $i>n$, the identity $\Phi_{p^i}(X)=\Phi_p(X^{p^{i-1}})$ gives
\[
 f_i(\zeta_{p^n}-1)=\Phi_p(1)=p\neq0.
\]
Therefore $q$ and every $f_i$ with $i\neq n$ are units in $A_{\mathfrak q_n}$.  Lemma~\ref{lem:unramified-cyclotomic-roots} proves the roots-of-unity condition.  Finally,
\[
 f_n=\Phi_{p^n}(q)=\frac{1-q^{p^n}}{1-q^{p^{n-1}}},
\]
which completes verification of Definition~\ref{def:cyclotomic-frobenius-datum}.
\end{proof}

\begin{corollary}\label{cor:witt-base-conclusions}
For every perfect field $k$ of characteristic $p$, put $K_k=\Frac(W(k)[[x]])$.  The symbols $\alpha_{n,k}=\{q,\Phi_{p^n}(q)\}$ have exact order $p^n$ and diagonal tame-symbol residues.  Moreover,
\begin{equation}\label{eq:witt-base-obstruction}
 \LimOne_nH^1(K_k,\mu_{p^n}^{\otimes2})\neq0
\end{equation}
and the natural map from $H^2_{\mathrm{cont}}(K_k,\Zp(2))$ to the ordinary inverse limit of its finite-coefficient $H^2$-groups has nonzero kernel.  The canonical torsion classes give an embedding
\[
 \bigoplus_{n\geq1}\Z/p^n\Z
 \lhook\joinrel\longrightarrow
 H^2_{\mathrm{cont}}(K_k,\Zp(2))\{p\}.
\]
On $U_{n,k}=\operatorname{Spec}W(k)[[x]][1/\Phi_{p^n}(q)]$, define the finite-coefficient and integral syntomic classes by the same Kummer and first-Chern-class cup products as in~\eqref{eq:syntomic-symbol} and~\eqref{eq:integral-syntomic-symbol}.  Their generic-fibre restrictions satisfy
\[
 \eta_{n,k}^*\alpha_{n,k,r}^{\mathrm{syn}}
 =h^2_{K_k,p^r}(\bar\alpha_{n,k}),
 \qquad
 \eta_{n,k}^*\alpha_{n,k}^{\mathrm{syn}}
 =\Theta_{K_k}(\alpha_{n,k}).
\]
\end{corollary}

\begin{proof}
Proposition~\ref{prop:witt-base-families} allows Theorem~\ref{thm:general-roos}, Corollaries~\ref{cor:general-cohomology}, \ref{cor:continuous-etale-kernel}, and~\ref{cor:canonical-continuous-lifts}, and Proposition~\ref{prop:general-alpha} to be applied directly.  The scheme $U_{n,k}$ is regular and flat over $\Z$, since it is a localization of $A_k$.  Bhatt--Mathew's finite-coefficient comparison therefore applies to the two Kummer classes of $q$ and $f_n$, and their cup product gives the first generic-fibre formula.  Bhatt--Lurie's weight-one comparison identifies the generic restriction of each integral syntomic first Chern class with the corresponding integral Kummer class.  Multiplicativity gives $\eta_{n,k}^*\alpha_{n,k}^{\mathrm{syn}}=h^2_{K_k}(\alpha_{n,k})$, and Proposition~\ref{prop:integral-galois-symbol-comparison} identifies this with $\Theta_{K_k}(\alpha_{n,k})$.
\end{proof}

\subsection{Families over Breuil--Kisin prism bases}

The Witt-vector construction also works over the standard Breuil--Kisin base.  The additional power-series variable does not affect the cyclotomic ramification calculation at the height-one prime $(p)$.

\begin{lemma}\label{lem:bk-cyclotomic-roots}
Let $k$ be a perfect field of characteristic $p$, put $\mathfrak S=W(k)[[u]]$ and $F_{\mathfrak S}=\Frac(\mathfrak S)$, and let $\zeta_{p^n}$ be a primitive $p^n$th root of unity.  Then the $p$-primary torsion subgroup of $F_{\mathfrak S}(\zeta_{p^n})^\times$ is exactly $\mu_{p^n}$.
\end{lemma}

\begin{proof}
Localization at the height-one prime $(p)$ gives a discrete valuation ring $\mathfrak S_{(p)}$ with residue field $k((u))$.  Let $v_0$ be its valuation on $F_{\mathfrak S}$, normalized by $v_0(p)=1$.  Put $L=F_{\mathfrak S}(\zeta_{p^n})$, $\pi=\zeta_{p^n}-1$, and $d=\varphi(p^n)$.  The minimal polynomial of $\pi$ is $\Phi_{p^n}(1+X)$, which is Eisenstein over $\mathfrak S_{(p)}$ and can be written as
\begin{equation}\label{eq:bk-eisenstein-equation}
 X^d+pa_{d-1}X^{d-1}+\cdots+pa_1X+p,
 \qquad a_i\in\mathfrak S_{(p)}.
\end{equation}
In particular, $[L:F_{\mathfrak S}]=d$.

Let $v$ be any extension of $v_0$ to $L$, and put $\alpha=v(\pi)$.  Substituting $\pi$ into~\eqref{eq:bk-eisenstein-equation}, the leading term has value $d\alpha$, the constant term has value $1$, and every intermediate term has value at least $1+i\alpha$ for some $1\leq i<d$.  If $\alpha\leq0$, the leading term would be the unique term of minimum value.  If $0<d\alpha<1$, it would again be the unique minimum; if $d\alpha>1$, the constant term would be the unique minimum.  Each alternative contradicts the vanishing of~\eqref{eq:bk-eisenstein-equation} at $\pi$.  Therefore $d\alpha=1$, so $v(\pi)=1/d$.  The fundamental inequality for a finite extension of valued fields, together with $v_0(F_{\mathfrak S}^\times)=\Z$ and $[L:F_{\mathfrak S}]=d$, now gives
\begin{equation}\label{eq:bk-value-group}
 v(L^\times)=\frac1d\Z=\frac1{\varphi(p^n)}\Z;
\end{equation}
see \cite[Chapters~I--II]{SerreLocalFields}.  This argument uses no completeness hypothesis on $\mathfrak S_{(p)}$.

If $L$ contained a root of unity $\zeta$ of exact order $p^m$ with $m>n$, then the standard valuation formula over $\Qp(\zeta)$ would give
\[
 v(\zeta-1)=\frac1{\varphi(p^m)}
 =\frac1{p^{m-n}\varphi(p^n)},
\]
contradicting~\eqref{eq:bk-value-group}.  Hence $m\leq n$, and every such root of unity belongs to $\mu_{p^n}$.
\end{proof}

For a power series $s(u)=\sum_{i\geq0}a_iu^i\in\mathfrak S$, write $s^\sigma(u)=\sum_{i\geq0}\sigma(a_i)u^i$, where $\sigma$ is the Witt Frobenius.

\begin{proposition}\label{prop:breuil-kisin-families}
Let $k$ be a perfect field of characteristic $p$, and retain the notation $\mathfrak S=W(k)[[u]]$.  On $A_{\mathrm{BK}}=\mathfrak S[[x]]$, define
\begin{equation}\label{eq:bk-base-frobenius}
 \varphi_{\mathrm{BK}}\!\left(\sum_{j\geq0}s_j(u)x^j\right)
 =\sum_{j\geq0}s_j^\sigma(u^p)v^j,
 \qquad v=(1+x)^p-1.
\end{equation}
Put $q=1+x$ and $d=\Phi_p(q)$.  Then $(A_{\mathrm{BK}},\varphi_{\mathrm{BK}},q,d)$ is a cyclotomic Frobenius datum.  Its orbit elements and residue fields are
\begin{equation}\label{eq:bk-residue-fields}
 f_n=\Phi_{p^n}(q),
 \qquad
 L_{n,k,\mathrm{BK}}\cong F_{\mathfrak S}(\zeta_{p^n}),
 \qquad F_{\mathfrak S}=\Frac(W(k)[[u]]).
\end{equation}
For every complete discretely valued extension $K/\Qp$ with residue field $k$, ring of integers $\mathcal O_K$, and uniformizer $\pi$, the kernel of $\mathfrak S\to\mathcal O_K$, $u\mapsto\pi$, is generated by an Eisenstein polynomial $E(u)$, and $(\mathfrak S,(E))$ is the corresponding Breuil--Kisin prism \cite[Example~1.3(3)]{BhattScholzePrisms}.  Thus~\eqref{eq:bk-base-frobenius} supplies Frobenius data over all these standard Breuil--Kisin prism bases, including those attached to totally ramified fields $K$.
\end{proposition}

\begin{proof}
The assignments $u\mapsto u^p$ and $x\mapsto v$ are continuous for the $(p,u,x)$-adic topology, so~\eqref{eq:bk-base-frobenius} defines a ring endomorphism.  Modulo $p$, the Witt Frobenius reduces to absolute Frobenius on $k$, while $u\mapsto u^p$ and $v\equiv x^p$; hence $\varphi_{\mathrm{BK}}(a)\equiv a^p\pmod p$ for every $a\in A_{\mathrm{BK}}$.  The ring $A_{\mathrm{BK}}=W(k)[[u,x]]$ is a three-dimensional regular local ring, hence a unique factorization domain, and is $p$-torsionfree.  Since $\sigma$ fixes the coefficients of $d$ and $\varphi_{\mathrm{BK}}(q)=q^p$, induction gives $\varphi_{\mathrm{BK}}^{n-1}(d)=\Phi_{p^n}(q)=f_n$.

The polynomial $f_n$ is distinguished in $x$ and Eisenstein at $p$ over $\mathfrak S$.  Weierstrass division and the substitution $x\mapsto\zeta_{p^n}-1$ give
\[
 A_{\mathrm{BK}}/(f_n)
 \cong\mathfrak S[x]/(f_n)
 \cong\mathfrak S[\zeta_{p^n}].
\]
Eisenstein irreducibility over $\mathfrak S_{(p)}$ shows that this quotient is a domain, so $\mathfrak q_n=(f_n)$ is a height-one prime with residue field $F_{\mathfrak S}(\zeta_{p^n})$, and the image of $q$ is $\zeta_{p^n}$.  If $i<n$, then $f_i(\zeta_{p^n}-1)\neq0$ because $\zeta_{p^n}$ is not a root of $\Phi_{p^i}$.  If $i>n$, then $\Phi_{p^i}(X)=\Phi_p(X^{p^{i-1}})$ gives $f_i(\zeta_{p^n}-1)=\Phi_p(1)=p\neq0$.  Consequently $q$ and every $f_i$ with $i\neq n$ are units in $(A_{\mathrm{BK}})_{\mathfrak q_n}$.  Lemma~\ref{lem:bk-cyclotomic-roots} proves the roots-of-unity condition.  Finally,
\[
 f_n=\Phi_{p^n}(q)=\frac{1-q^{p^n}}{1-q^{p^{n-1}}},
\]
which verifies all the conditions in Definition~\ref{def:cyclotomic-frobenius-datum}.  The final prism assertion is the standard Breuil--Kisin example cited in the proposition.
\end{proof}

\begin{corollary}\label{cor:breuil-kisin-conclusions}
Put $K_{k,\mathrm{BK}}=\Frac(A_{\mathrm{BK}})$ and $\alpha_{n,k,\mathrm{BK}}=\{q,\Phi_{p^n}(q)\}$.  Then $\alpha_{n,k,\mathrm{BK}}$ has exact order $p^n$ and diagonal tame-symbol residues.  Moreover,
\begin{equation}\label{eq:bk-obstruction}
 \LimOne_nH^1(K_{k,\mathrm{BK}},\mu_{p^n}^{\otimes2})\neq0,
\end{equation}
the natural map from $H^2_{\mathrm{cont}}(K_{k,\mathrm{BK}},\Zp(2))$ to the ordinary inverse limit of its finite-coefficient $H^2$-groups has nonzero kernel, and the canonical torsion classes give an embedding
\[
 \bigoplus_{n\geq1}\Z/p^n\Z
 \lhook\joinrel\longrightarrow
 H^2_{\mathrm{cont}}(K_{k,\mathrm{BK}},\Zp(2))\{p\}.
\]
On $U_{n,k,\mathrm{BK}}=\operatorname{Spec}A_{\mathrm{BK}}[1/f_n]$, define the integral syntomic class by
\[
 \alpha_{n,k,\mathrm{BK}}^{\mathrm{syn}}
 =c_{1,U_{n,k,\mathrm{BK}}}^{\mathrm{syn}}(q)
 \smile c_{1,U_{n,k,\mathrm{BK}}}^{\mathrm{syn}}(f_n).
\]
Its generic-fibre restriction is $\Theta_{K_{k,\mathrm{BK}}}(\alpha_{n,k,\mathrm{BK}})$, of exact order $p^n$.  If $\sigma_{n,k,\mathrm{BK}}=\sigma_{U_{n,k,\mathrm{BK}}}(q,f_n)$, then
\begin{equation}\label{eq:bk-trace-realization}
 \operatorname{trc}^{\mathrm{syn}}_{U_{n,k,\mathrm{BK}},2}
 (\sigma_{n,k,\mathrm{BK}})
 =\alpha_{n,k,\mathrm{BK}}^{\mathrm{syn}}.
\end{equation}
Moreover, if $\Phi_{n,k,\mathrm{BK}}:U_{n+1,k,\mathrm{BK}}\to U_{n,k,\mathrm{BK}}$ is induced by $\varphi_{\mathrm{BK}}$, then
\begin{equation}\label{eq:bk-trace-frobenius}
 \Phi_{n,k,\mathrm{BK}}^*
 \operatorname{trc}^{\mathrm{syn}}_{U_{n,k,\mathrm{BK}},2}
 (\sigma_{n,k,\mathrm{BK}})
 =p\,\operatorname{trc}^{\mathrm{syn}}_{U_{n+1,k,\mathrm{BK}},2}
 (\sigma_{n+1,k,\mathrm{BK}}).
\end{equation}
The finite-coefficient Kummer cup products on the same open models likewise have the Galois-symbol classes as their generic-fibre restrictions.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:breuil-kisin-families} makes Theorem~\ref{thm:general-roos}, Corollaries~\ref{cor:general-cohomology}, \ref{cor:continuous-etale-kernel}, and~\ref{cor:canonical-continuous-lifts}, and Proposition~\ref{prop:general-alpha} directly applicable.  The open model is regular and flat over $\Z$, since it is a localization of $A_{\mathrm{BK}}$.  Bhatt--Mathew's finite-coefficient comparison applies to the Kummer classes of $q$ and $f_n$, and multiplicativity of generic-fibre restriction gives the stated Galois-symbol formula for their cup product.  Bhatt--Lurie's weight-one comparison identifies the generic restriction of each integral syntomic first Chern class with the corresponding integral Kummer class.  Multiplicativity therefore identifies the generic restriction of $\alpha_{n,k,\mathrm{BK}}^{\mathrm{syn}}$ with $h^2_{K_{k,\mathrm{BK}}}(\alpha_{n,k,\mathrm{BK}})$, and Proposition~\ref{prop:integral-galois-symbol-comparison} identifies this with the normalized torsion lift, whose order is $p^n$ by Proposition~\ref{prop:general-alpha}.  Finally,~\eqref{eq:bk-trace-realization} is Proposition~\ref{prop:general-symbol-trace}(a) applied to the units $q$ and $f_n$.  Since $\varphi_{\mathrm{BK}}(q)=q^p$ and $\varphi_{\mathrm{BK}}(f_n)=f_{n+1}$, naturality in Proposition~\ref{prop:general-symbol-trace}(b) gives
\[
 \Phi_{n,k,\mathrm{BK}}^*\operatorname{trc}^{\mathrm{syn}}_{U_{n,k,\mathrm{BK}},2}
 (\sigma_{n,k,\mathrm{BK}})
 =\operatorname{trc}^{\mathrm{syn}}_{U_{n+1,k,\mathrm{BK}},2}
 \bigl(\sigma_{U_{n+1,k,\mathrm{BK}}}(q^p,f_{n+1})\bigr)
 =p\,\operatorname{trc}^{\mathrm{syn}}_{U_{n+1,k,\mathrm{BK}},2}
 (\sigma_{n+1,k,\mathrm{BK}}),
\]
which is~\eqref{eq:bk-trace-frobenius}.
\end{proof}

\begin{remark}\label{rem:breuil-kisin-scope}
Proposition~\ref{prop:breuil-kisin-families} constructs data over the Breuil--Kisin prism ring $\mathfrak S$, with an additional independent variable $x$.  The passage from this prism base to a quotient $\mathcal O_K=\mathfrak S/(E(u))$ is a separate question and is resolved below.
\end{remark}

\subsection{Descent obstructions and Lubin--Tate classification}

The standard Breuil--Kisin coordinates do not descend through the Eisenstein quotient.  For finite ramified extensions of $\Qp$, a stronger valuation argument excludes every Frobenius lift, including lifts which need not preserve the coefficient field inside a power-series ring.

\begin{proposition}\label{prop:no-ramified-frobenius-lift}
Let $K/\Qp$ be a finite extension of ramification index $e>1$.  Then $\mathcal O_K$ admits no ring endomorphism $\varphi$ satisfying
\[
 \varphi(a)\equiv a^p\pmod{p\mathcal O_K}
 \qquad(a\in\mathcal O_K).
\]
\end{proposition}

\begin{proof}
A unital ring endomorphism fixes $\mathbf Z$ and satisfies $\varphi(p^N\mathcal O_K)\subseteq p^N\mathcal O_K$ for every $N$.  It is therefore continuous for the $p$-adic topology and fixes $\Zp$, the $p$-adic completion of $\mathbf Z$ in $\mathcal O_K$.  It extends to an endomorphism of $K$ by $\varphi(a/p^N)=\varphi(a)/p^N$.  This extension is $\Qp$-linear and injective, hence an automorphism of the finite-dimensional $\Qp$-vector space $K$.  Its restriction to $\mathcal O_K$ is consequently an automorphism: $\mathcal O_K$ is the integral closure of $\Zp$ in $K$, and both $\varphi$ and $\varphi^{-1}$ fix $\Zp$ and preserve integrality.

Choose a uniformizer $\pi$ of $\mathcal O_K$, and normalize the valuation $v$ by $v(\pi)=1$, so $v(p)=e$.  Since $\varphi$ is an automorphism of $\mathcal O_K$, the element $\varphi(\pi)$ is again a uniformizer.  On the other hand, the Frobenius-lift congruence gives
\[
 \varphi(\pi)=\pi^p+pa
 \qquad\text{for some }a\in\mathcal O_K.
\]
This yields
\[
 v(\varphi(\pi))\geq\min\{p,e\}>1,
\]
contradicting $v(\varphi(\pi))=1$.
\end{proof}

\begin{corollary}\label{cor:no-ramified-power-series-lift}
If $K/\Qp$ is finite and ramified, then $\mathcal O_K[[x]]$ admits no Frobenius lift.  In particular, no cyclotomic Frobenius datum in the sense of Definition~\ref{def:cyclotomic-frobenius-datum} has underlying ring $\mathcal O_K[[x]]$.
\end{corollary}

\begin{proof}
Suppose $\varphi$ were a Frobenius lift on $\mathcal O_K[[x]]$.  Evaluation at $x=0$ defines a ring endomorphism $\psi$ of $\mathcal O_K$ by $\psi(a)=\varphi(a)|_{x=0}$.  Evaluating the congruence $\varphi(a)-a^p\in p\mathcal O_K[[x]]$ at $x=0$ gives $\psi(a)-a^p\in p\mathcal O_K$.  Proposition~\ref{prop:no-ramified-frobenius-lift} excludes such a $\psi$.  The final assertion follows from Definition~\ref{def:cyclotomic-frobenius-datum}(i).
\end{proof}

\begin{proposition}\label{prop:bk-no-descent}
Retain the notation of Proposition~\ref{prop:breuil-kisin-families}, and write
\[
 E^\sigma(u)=\sum_i\sigma(a_i)u^i
 \qquad\text{if}\qquad
 E(u)=\sum_i a_iu^i.
\]
For every $K$ and every uniformizer $\pi$ considered there, the standard lift $\varphi_{\mathrm{BK}}$ does not descend through the quotient $\mathfrak S[[x]]\to\mathcal O_K[[x]]$, $u\mapsto\pi$.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:bk-base-frobenius} gives
\begin{equation}\label{eq:bk-frobenius-eisenstein}
 \varphi_{\mathrm{BK}}(E(u))=E^\sigma(u^p).
\end{equation}
If the lift descended, the image of $E$ would have to vanish in $\mathcal O_K[[x]]$, so $E^\sigma(\pi^p)=0$ would hold.

Let $e=\deg E$, and extend the valuation on $K$, normalized by $v(p)=1$, to an algebraic closure.  Since $E$ is Eisenstein of degree $e$ over $W(k)$, one has $v(\pi)=1/e$.  The Witt Frobenius $\sigma$ is an automorphism of $W(k)$ and preserves $p$-adic divisibility, so $E^\sigma$ is again Eisenstein of degree $e$.  Its Newton polygon therefore has a single slope $1/e$; every root $\beta$ of $E^\sigma$ satisfies $v(\beta)=1/e$.  But $\pi^p$ has valuation $p/e$, which is different from $1/e$ because $p>1$.  Thus $E^\sigma(\pi^p)\neq0$, contradicting~\eqref{eq:bk-frobenius-eisenstein}.
\end{proof}

The final Lubin--Tate replacement is also rigid.  Its first division layer already distinguishes the multiplicative formal group from every nonmultiplicative choice.

\begin{proposition}\label{prop:lubin-tate-rigidity}
Let $F/\Qp$ be a finite extension with ramification index $e$, residue degree $f$, and residue cardinality $q=p^f$.  Choose a uniformizer $\pi$, and let $\mathscr F$ be a Lubin--Tate formal $\mathcal O_F$-module whose endomorphism $[\pi]$ is a polynomial of degree $q$ with leading term $X^q$ and satisfies
\[
 [\pi](X)\equiv\pi X\pmod{X^2},
 \qquad
 [\pi](X)\equiv X^q\pmod{\pi}.
\]
Put $P_1(X)=[\pi](X)/X$, and let $\alpha$ be a root of $P_1$ in an algebraic closure of $F$.  If $1+\alpha$ is a primitive $p$th root of unity, then
\[
 F=\Qp,\qquad \pi=p,\qquad [\pi](X)=(1+X)^p-1.
\]
\end{proposition}

\begin{proof}
The first Lubin--Tate division polynomial $P_1$ is Eisenstein of degree $q-1$, and $F(\alpha)/F$ is totally ramified of degree $q-1$ with uniformizer $\alpha$ \cite{LubinTate}.  Normalize the valuation $v$ on $F(\alpha)$ by $v(\pi)=1$.  Then
\[
 v(\alpha)=\frac1{q-1},
 \qquad v(p)=e.
\]
If $1+\alpha=\zeta_p$ is a primitive $p$th root of unity, then $\alpha=\zeta_p-1$.  Since $\Phi_p(1+X)$ is Eisenstein of degree $p-1$ over $\Qp$, the valuation of $\zeta_p-1$ is $v(p)/(p-1)$.  Consequently,
\begin{equation}\label{eq:lt-first-valuation}
 \frac1{q-1}=\frac{e}{p-1},
 \qquad\text{or equivalently}\qquad p-1=e(q-1).
\end{equation}
Because $q=p^f\geq p$ and $e\geq1$, equality in~\eqref{eq:lt-first-valuation} forces $e=f=1$.  Thus $F=\Qp$ and $q=p$.

The polynomials $P_1(X)$ and $\Phi_p(1+X)$ are now both monic and irreducible of degree $p-1$, and they have the common root $\alpha=\zeta_p-1$.  They therefore coincide.  Comparison of constant terms gives $\pi=p$, while multiplication by $X$ gives
\[
 [\pi](X)=X\Phi_p(1+X)=(1+X)^p-1,
\]
as asserted.
\end{proof}

\begin{corollary}\label{cor:lt-no-nonmultiplicative-datum}
For $n\geq1$, put $P_n(X)=[\pi^n](X)/[\pi^{n-1}](X)$.  The standard Lubin--Tate division-tower candidate with $t=1+x$, $d=P_1$, and orbit elements $P_n$ cannot satisfy Definition~\ref{def:cyclotomic-frobenius-datum}(b) at $n=1$ unless $F=\Qp$, $\pi=p$, and $[p](X)=(1+X)^p-1$.  In particular, no nonmultiplicative Lubin--Tate division tower yields a cyclotomic Frobenius datum by this replacement.
\end{corollary}

\begin{proof}
At the prime $(P_1)$, the image of $x$ is a root $\alpha$ of $P_1$, and Definition~\ref{def:cyclotomic-frobenius-datum}(b) requires $1+\alpha$ to be a primitive $p$th root of unity.  Proposition~\ref{prop:lubin-tate-rigidity} gives the stated necessary conditions, which are precisely the multiplicative $q$-de Rham choice.
\end{proof}

The first-layer argument admits the following strengthening.  Allowing an arbitrary unit $t$ and using the entire division tower determines not only the formal group, but also the unit and the Frobenius lift.

\begin{theorem}\label{thm:lt-complete-classification}
Retain the notation of Proposition~\ref{prop:lubin-tate-rigidity}, put $A=\mathcal O_F[[x]]$, and define the standard division polynomials
\[
 P_n(X)=\frac{[\pi^n](X)}{[\pi^{n-1}](X)}\qquad(n\geq1).
\]
Suppose that $t\in A^\times$ and that $(A,\varphi,t,P_1)$ is a cyclotomic Frobenius datum whose orbit satisfies $f_n=P_n$ for every $n\geq1$.  Then $F=\Qp$, $\pi=p$, and there is a unique $c\in\Zp$ satisfying $c^{p-1}=1$ such that
\begin{equation}\label{eq:lt-classified-datum}
 t=1+cx,\qquad
 [p](X)=X\Phi_p(1+cX)
 =c^{-1}\bigl((1+cX)^p-1\bigr),
\end{equation}
and $\varphi$ fixes $\Zp$ and satisfies $\varphi(x)=[p](x)$.

Conversely, for every $c\in\Zp$ with $c^{p-1}=1$, the formulas~\eqref{eq:lt-classified-datum}, together with $d=\Phi_p(1+cx)$ and $\varphi(x)=[p](x)$, define a cyclotomic Frobenius datum with $f_n=P_n$.  The $\Zp$-algebra automorphism $\tau_c$ of $\Zp[[x]]$ sending $x$ to $cx$ identifies it with the standard $q$-de Rham datum.  Thus there are exactly $p-1$ such linear representatives and precisely one class up to coordinate isomorphism.
\end{theorem}

\begin{proof}
Corollary~\ref{cor:no-ramified-power-series-lift} shows that $F/\Qp$ is unramified.  Definition~\ref{def:cyclotomic-frobenius-datum}(c) and the orbit hypothesis give
\begin{equation}\label{eq:lt-all-layer-cyclotomic}
 P_n(x)=\Phi_{p^n}(t)\qquad(n\geq1).
\end{equation}
Let $a=t(0)\in\mathcal O_F^\times$.  Since $[\pi^n](X)\equiv\pi^nX\pmod{X^2}$, equation~\eqref{eq:lt-all-layer-cyclotomic} yields
\begin{equation}\label{eq:lt-constant-all-layers}
 \Phi_{p^n}(a)=\pi\qquad(n\geq1).
\end{equation}
Reducing the case $n=1$ modulo $p$ gives $(\bar a-1)^{p-1}=0$, hence $a\equiv1\pmod p$.  Moreover, for every $r\geq0$,
\[
 \Phi_p(a^{p^r})=\Phi_{p^{r+1}}(a)=\pi.
\]
Thus all the elements $a^{p^r}$ belong to the finite set of roots in $F$ of $\Phi_p(T)-\pi$.  There are therefore integers $0\leq r<s$ with $a^{p^r}=a^{p^s}$.  Since $a\neq0$, this makes $a$ a root of unity.  In the unramified field $F$, every root of unity has order prime to $p$, and reduction modulo $p$ is injective on these roots \cite[Chapter~II]{SerreLocalFields}.  The congruence $a\equiv1\pmod p$ consequently forces $a=1$.  Equation~\eqref{eq:lt-constant-all-layers} then gives $\pi=\Phi_p(1)=p$.

The identity $P_2(X)=P_1([\pi]X)$ and the first two cases of~\eqref{eq:lt-all-layer-cyclotomic} now give
\begin{equation}\label{eq:lt-second-layer}
 \Phi_p(t([p]x))=\Phi_p(t(x)^p).
\end{equation}
For indeterminates $U,V$, write
\[
 \Phi_p(U)-\Phi_p(V)=(U-V)H_p(U,V).
\]
Both arguments in~\eqref{eq:lt-second-layer} have constant term $1$, while
\[
 H_p(1,1)=\Phi_p'(1)=\frac{p(p-1)}2\neq0.
\]
If the two arguments were different, their difference would be a nonzerodivisor in the domain $\mathcal O_F[[x]]$, forcing $H_p$ evaluated at them to vanish and contradicting its nonzero constant term.  Hence
\begin{equation}\label{eq:lt-functional-equation}
 t([p]x)=t(x)^p.
\end{equation}

Reduce~\eqref{eq:lt-all-layer-cyclotomic} at $n=1$ modulo $p$.  Since $P_1(X)\equiv X^{q-1}\pmod p$ and $\Phi_p(T)\equiv(T-1)^{p-1}\pmod p$, the element $\bar t-1\in k[[x]]$ is nonzero and has a finite order $m=\ord_x(\bar t-1)$ satisfying
\begin{equation}\label{eq:lt-special-fibre-order}
 m(p-1)=q-1.
\end{equation}
On the other hand, reduction of~\eqref{eq:lt-functional-equation} gives $\bar t(x^q)=\bar t(x)^p$.  Subtracting $1$ and comparing orders of vanishing yields $qm=pm$, hence $q=p$.  Therefore $F=\Qp$, and~\eqref{eq:lt-special-fibre-order} gives $m=1$.

Put $u=t-1$ and $H=u/x$.  Since $u(0)=0$ and $m=1$, the series $H$ is a unit in $\Zp[[x]]$.  Using $[p](x)=xP_1(x)$, $P_1=\Phi_p(t)$, and~\eqref{eq:lt-functional-equation}, obtain
\[
 [p](x)H([p]x)
 =u([p]x)
 =u(x)P_1(x)
 =[p](x)H(x).
\]
Cancellation of the nonzero element $[p](x)$ gives
\begin{equation}\label{eq:lt-h-invariance}
 H([p]x)=H(x).
\end{equation}
Let $I=(p,x)\subset\Zp[[x]]$.  Since $[p](X)\in I$ and $[p]$ maps $I^r$ into $I^{r+1}$, the iterates $[p]^{\circ r}(x)$ tend to zero in the $I$-adic topology.  Iterating~\eqref{eq:lt-h-invariance} and using continuity of evaluation of $H$ gives $H(x)=H(0)$.  Writing $c=H(0)$ therefore gives $t=1+cx$, with $c\in\Zp^\times$.  Comparison of the leading terms in $[p](X)=X\Phi_p(1+cX)$ gives $c^{p-1}=1$.

It remains to determine $\varphi$.  Because $F=\Qp$, the endomorphism $\varphi$ fixes $\Zp$.  The orbit relation $\varphi(P_1)=P_2$ and $P_1=\Phi_p(t)$ give
\[
 \Phi_p(\varphi(t))=\Phi_p(t^p).
\]
Both arguments again have constant term $1$, so the factorization argument used after~\eqref{eq:lt-second-layer} proves $\varphi(t)=t^p$.  Since $t=1+cx$ with $c$ a unit,
\[
 \varphi(x)=c^{-1}\bigl((1+cx)^p-1\bigr)=[p](x).
\]
This completes the necessity assertion.

For the converse, let $\varphi_{\mathrm{qdr}}$ be the standard $q$-de Rham lift on $\Zp[[x]]$, and put $\tau_c(x)=cx$.  Define
\[
 \varphi_c=\tau_c^{-1}\circ\varphi_{\mathrm{qdr}}\circ\tau_c,\qquad
 t_c=\tau_c(1+x)=1+cx,\qquad
 d_c=\tau_c(\Phi_p(1+x))=\Phi_p(1+cx).
\]
Then $\varphi_c$ fixes $\Zp$ and
\[
 \varphi_c(x)=c^{-1}\bigl((1+cx)^p-1\bigr)=x\Phi_p(1+cx).
\]
The condition $c^{p-1}=1$ gives $\varphi_c(x)\equiv x^p\pmod p$, so $\varphi_c$ is a Frobenius lift.  Proposition~\ref{prop:witt-base-families} with $k=\Fp$ verifies the standard datum; transport by the ring automorphism $\tau_c$ verifies all the axioms for $(\Zp[[x]],\varphi_c,t_c,d_c)$.  Its orbit is
\[
 P_n(x)=\Phi_{p^n}(1+cx)
 =\frac{c^{-1}((1+cx)^{p^n}-1)}{c^{-1}((1+cx)^{p^{n-1}}-1)}
 =\frac{[p^n](x)}{[p^{n-1}](x)}.
\]
The polynomial $[p](X)$ has degree $p$, leading term $X^p$, derivative $p$ at the origin, and reduction $X^p$ modulo $p$, so it satisfies the hypotheses of Proposition~\ref{prop:lubin-tate-rigidity}.  Finally, $\tau_c$ supplies the asserted coordinate isomorphism, and $c$ is recovered from $t$ as its linear coefficient.
\end{proof}

\begin{remark}\label{rem:descent-lubin-tate-scope}
Proposition~\ref{prop:bk-no-descent} concerns the standard quotient coordinates and does not conflict with the direct unramified construction in Proposition~\ref{prop:witt-base-families}.  Corollary~\ref{cor:no-ramified-power-series-lift} is stated for finite ramified extensions of $\Qp$.  Theorem~\ref{thm:lt-complete-classification} classifies every datum whose divisor orbit is a standard Lubin--Tate division tower, with no restriction on the initial unit, and also determines its Frobenius lift.  It does not address divisor orbits on other base rings or orbits not arising from such a division tower.
\end{remark}

\subsection{Frobenius compatibility in the \texorpdfstring{$q$}{q}-de Rham case}

For the $q$-de Rham datum, the field embedding induced by $\varphi$ also relates the comparison classes for consecutive values of $n$.  Write $\varphi_*$ for the covariant map on Milnor $K$-theory and $\varphi^*$ for pullback on Galois or continuous \'etale cohomology.  Let
\[
 j_n:L_n\longrightarrow L_{n+1}
\]
be the residue-field embedding induced by $\varphi$.

\begin{proposition}\label{prop:qdr-frobenius-compatibility}
For the $q$-de Rham Frobenius datum, the following identities hold for every $n\geq1$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item $\varphi_*(\alpha_n)=p\alpha_{n+1}$ in $\KTwo(K)$;
 \item $\varphi^*\mathfrak a_n=p\mathfrak a_{n+1}$ and
 $j_n^*\kappa_n=p\kappa_{n+1}$;
 \item $\varphi^*\widetilde{\mathfrak a}_n=p\widetilde{\mathfrak a}_{n+1}$.
\end{enumerate}
More precisely, $\varphi^{-1}(\mathfrak q_{n+1})=\mathfrak q_n$, the induced local extension has ramification index one, and
\begin{equation}\label{eq:qdr-residue-field-frobenius}
 j_n(\zeta_{p^n})=\zeta_{p^{n+1}}^p.
\end{equation}
Under either of the embeddings~\eqref{eq:inverse-limit-explicit-torsion} and~\eqref{eq:continuous-explicit-torsion}, Frobenius pullback sends the $n$th standard generator to $p$ times the $(n+1)$st generator.  Its restriction to either explicit torsion subgroup is injective.
\end{proposition}

\begin{proof}
The endomorphism $\varphi$ is injective: Weierstrass division by the distinguished polynomial $(Y+1)^p-t^p$ over $\Zp[[t^p-1]]$ shows that $A$ is free of rank $p$ over its image $\Zp[[t^p-1]]$, with basis $1,t,\ldots,t^{p-1}$.  It therefore extends to an embedding of $K$ into itself.  Proposition~\ref{prop:delta-on-power-series} gives $\varphi(t)=t^p$, while Theorem~\ref{thm:q-de-rham-prism} gives $\varphi(f_n)=f_{n+1}$.  Bimultiplicativity of Milnor symbols therefore yields
\begin{equation}\label{eq:qdr-symbol-frobenius}
 \varphi_*(\alpha_n)
 =\{t^p,f_{n+1}\}
 =p\{t,f_{n+1}\}
 =p\alpha_{n+1},
\end{equation}
which is part~(a).

The prime $\varphi^{-1}(\mathfrak q_{n+1})$ contains $\mathfrak q_n$ because $\varphi(f_n)=f_{n+1}$.  If this containment were strict, the contracted prime would be the maximal ideal $(p,x)$, since $A$ is a two-dimensional regular local ring.  This is impossible because $\varphi(p)=p\notin\mathfrak q_{n+1}$.  Thus the contraction equals $\mathfrak q_n$, and $\varphi$ induces a local homomorphism
\[
 A_{\mathfrak q_n}\longrightarrow A_{\mathfrak q_{n+1}},\qquad f_n\longmapsto f_{n+1}.
\]
Both elements are uniformizers, so the extension of the fraction fields has ramification index one.  Passing to residue fields gives~\eqref{eq:qdr-residue-field-frobenius}, because $\varphi(t)=t^p$.

For an inclusion of discrete valuation fields of ramification index one, naturality of the residue maps gives
\begin{equation}\label{eq:qdr-etale-residue-naturality}
 \partial_{\mathfrak q_{n+1},r}^{\mathrm{\acute et}}
 \bigl(\varphi^*h^2_{K,p^r}(\bar\alpha_n)\bigr)
 =j_n^*\bigl(\partial_{\mathfrak q_n,r}^{\mathrm{\acute et}}
 h^2_{K,p^r}(\bar\alpha_n)\bigr).
\end{equation}
The tame-symbol instance of the same naturality follows directly from~\eqref{eq:tame-definition}: valuations and the sign are unchanged, and the unit residues are mapped by $j_n$.  The cohomological instance follows by applying naturality of the localization and Hochschild--Serre spectral sequences underlying the residue construction in \cite[Section~7.5]{GilleSzamuely}; ramification index one preserves the inertia factor, while the residue-field quotient is mapped by $j_n$.

Naturality of Kummer classes and of the cup-product Galois symbol under field embeddings, applied to~\eqref{eq:qdr-symbol-frobenius}, gives
\[
 \varphi^*h^2_{K,p^r}(\bar\alpha_n)
 =p\,h^2_{K,p^r}(\bar\alpha_{n+1}).
\]
These pullbacks commute with the coefficient reductions $\mu_{p^{r+1}}\to\mu_{p^r}$.  Taking inverse limits over $r$ proves the first identity in part~(b).  Similarly,~\eqref{eq:qdr-residue-field-frobenius} and naturality of the Kummer map give
\[
 j_n^*h^1_{L_n,p^r}(\bar\zeta_{p^n})
 =h^1_{L_{n+1},p^r}(\zeta_{p^{n+1}}^p)
 =p\,h^1_{L_{n+1},p^r}(\bar\zeta_{p^{n+1}}),
\]
and passage to the inverse limit proves the second identity.  Equations~\eqref{eq:qdr-etale-residue-naturality} and~\eqref{eq:general-etale-diagonal} show that the two residual computations of $\varphi^*\mathfrak a_n$ agree.

For part~(c), naturality of the isomorphism in Theorem~\ref{thm:arbitrary-field-k2-comparison}, and hence of its sign-normalized form $\Theta_K$, gives
\[
 \varphi^*\widetilde{\mathfrak a}_n
 =\varphi^*\Theta_K(\alpha_n)
 =\Theta_K\bigl(\varphi_*\alpha_n\bigr)
 =p\Theta_K(\alpha_{n+1})
 =p\widetilde{\mathfrak a}_{n+1}.
\]
The formula on standard generators is now immediate.  If a finitely supported family $(a_n)$, with $a_n\in\Z/p^n\Z$, satisfies $\sum_n pa_n e_{n+1}=0$, then $pa_n=0$ in $\Z/p^{n+1}\Z$ for every $n$.  This congruence is equivalent to $a_n=0$ in $\Z/p^n\Z$, proving the final injectivity assertion.
\end{proof}

\subsection{Finite-coefficient syntomic realization}

For a scheme $X$, let $(\Z/p^r\Z)(i)_X$ denote the syntomic complex of Bhatt--Lurie, regarded as an object of the derived category of \'etale sheaves on $X$ \cite[Notation~1.1]{BhattMathewTateTwists}.  Its weight-one Kummer map and its multiplicative structure give natural maps
\begin{equation}\label{eq:syntomic-kummer}
 \rho_{X,r}:\mathcal O(X)^\times\longrightarrow
 H^1\!\left(X,(\Z/p^r\Z)(1)_X\right)
\end{equation}
and cup products between the resulting cohomology groups.  On $X[1/p]$, the complex $(\Z/p^r\Z)(i)_X$ is the usual \'etale Tate twist $\mu_{p^r}^{\otimes i}$, and $\rho_{X,r}$ restricts to the classical Kummer map \cite[Examples~1.2 and~1.5]{BhattMathewTateTwists}.

For the $q$-de Rham datum, put
\begin{equation}\label{eq:syntomic-open-model}
 R_n=A[1/f_n],\qquad U_n=\operatorname{Spec}R_n.
\end{equation}
Both $q$ and $f_n$ are units in $R_n$.  Moreover, $U_n$ is regular and flat over $\Z$, since it is a localization of the regular ring $A=\Zp[[x]]$.  It therefore satisfies the $F$-smoothness hypothesis in the general comparison theorem for syntomic complexes \cite[Theorem~1.8 and Theorem~4.15]{BhattMathewTateTwists}.  Define
\begin{equation}\label{eq:syntomic-symbol}
 \alpha_{n,r}^{\mathrm{syn}}
 =\rho_{U_n,r}(q)\smile\rho_{U_n,r}(f_n)
 \in H^2\!\left(U_n,(\Z/p^r\Z)(2)_{U_n}\right).
\end{equation}
The generic point of $U_n$ is $\eta_n:\operatorname{Spec}K\to U_n$.

\begin{proposition}\label{prop:qdr-syntomic-realization}
The classes~\eqref{eq:syntomic-symbol} have the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every $n,r\geq1$, generic-fibre restriction gives
 \begin{equation}\label{eq:syntomic-generic-comparison}
  \eta_n^*\alpha_{n,r}^{\mathrm{syn}}
  =h^2_{K,p^r}(\bar\alpha_n)
  \in H^2(K,\mu_{p^r}^{\otimes2}).
 \end{equation}
 \item The classes are compatible with reduction of coefficients.  Consequently,
 \begin{equation}\label{eq:syntomic-inverse-limit-class}
  \mathfrak a_n^{\mathrm{syn}}
  =(\alpha_{n,r}^{\mathrm{syn}})_{r\geq1}
  \in\Lim_rH^2\!\left(U_n,(\Z/p^r\Z)(2)_{U_n}\right)
 \end{equation}
 satisfies $\eta_n^*\mathfrak a_n^{\mathrm{syn}}=\mathfrak a_n$.  In particular,
 $p^{n-1}\mathfrak a_n^{\mathrm{syn}}\neq0$.
 \item Let $\Phi_n:U_{n+1}\to U_n$ be the restriction of
 $\operatorname{Spec}(\varphi)$.  Then
 \begin{equation}\label{eq:syntomic-frobenius-compatibility}
  \Phi_n^*\alpha_{n,r}^{\mathrm{syn}}
  =p\,\alpha_{n+1,r}^{\mathrm{syn}},
  \qquad
  \Phi_n^*\mathfrak a_n^{\mathrm{syn}}
  =p\,\mathfrak a_{n+1}^{\mathrm{syn}}.
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The comparison map from the syntomic complex to truncated $p$-adic nearby cycles is natural and multiplicative.  On the generic fibre it is the identification with the usual \'etale Tate twist, and it carries the Kummer map~\eqref{eq:syntomic-kummer} to the classical Kummer map; see \cite[Examples~1.2 and~1.5 and Theorem~1.8]{BhattMathewTateTwists}.  Pulling back to the generic point therefore gives
\[
 \eta_n^*\alpha_{n,r}^{\mathrm{syn}}
 =h^1_{K,p^r}(\bar q)\smile h^1_{K,p^r}(\bar f_n)
 =h^2_{K,p^r}(\bar\alpha_n),
\]
where the last equality is the cup-product normalization of the Galois symbol in Proposition~\ref{prop:continuous-to-finite-galois-symbol}.  This proves part~(a).

Naturality of Kummer classes and cup products with respect to the coefficient projections proves compatibility in part~(b).  The generic-fibre formula then follows from part~(a) and the definition of $\mathfrak a_n$ in Corollary~\ref{cor:inverse-limit-galois-symbols}.  Since $\mathfrak a_n$ has exact order $p^n$, its inverse-limit realization satisfies $p^{n-1}\mathfrak a_n^{\mathrm{syn}}\neq0$.

Finally, $\varphi(f_n)=f_{n+1}$ implies that $\varphi:R_n\to R_{n+1}$ is well defined and that $\operatorname{Spec}(\varphi)$ restricts to $\Phi_n:U_{n+1}\to U_n$.  Naturality of~\eqref{eq:syntomic-kummer} and of the cup product, together with $\varphi(q)=q^p$, gives
\[
 \Phi_n^*\alpha_{n,r}^{\mathrm{syn}}
 =\rho_{U_{n+1},r}(q^p)\smile\rho_{U_{n+1},r}(f_{n+1})
 =p\,\alpha_{n+1,r}^{\mathrm{syn}}.
\]
Passage to the inverse limit over $r$ proves the second identity in~\eqref{eq:syntomic-frobenius-compatibility}.  On generic points, this is the finite-coefficient identity in Proposition~\ref{prop:qdr-frobenius-compatibility}(b).
\end{proof}

The integral $p$-adic refinement uses the syntomic first Chern class at the level of complexes.  For every scheme $X$, Bhatt--Lurie construct a natural map
\begin{equation}\label{eq:integral-syntomic-chern}
 c_{1,X}^{\mathrm{syn}}:R\Gamma_{\mathrm{\acute et}}(X,\mathbf G_m)[-1]
 \longrightarrow R\Gamma_{\mathrm{syn}}(X,\Zp(1)),
\end{equation}
which identifies the target with the $p$-completion of the source \cite[Proposition~8.4.14 and Variant~8.4.15]{BhattLurieAbsolute}.  For $u\in\mathcal O(X)^\times$, its cohomology class in $H^1_{\mathrm{syn}}(X,\Zp(1))$ is again denoted by $c_{1,X}^{\mathrm{syn}}(u)$.  Define
\begin{equation}\label{eq:integral-syntomic-symbol}
 \alpha_n^{\mathrm{syn}}
 =c_{1,U_n}^{\mathrm{syn}}(q)\smile c_{1,U_n}^{\mathrm{syn}}(f_n)
 \in H^2_{\mathrm{syn}}(U_n,\Zp(2)).
\end{equation}

\begin{proposition}\label{prop:integral-syntomic-realization}
The integral classes~\eqref{eq:integral-syntomic-symbol} have the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item The reduction of $\alpha_n^{\mathrm{syn}}$ modulo $p^r$ is
 $\alpha_{n,r}^{\mathrm{syn}}$.  Thus the canonical map to the ordinary inverse limit sends $\alpha_n^{\mathrm{syn}}$ to $\mathfrak a_n^{\mathrm{syn}}$.
 \item Frobenius satisfies
 \begin{equation}\label{eq:integral-syntomic-frobenius}
  \Phi_n^*\alpha_n^{\mathrm{syn}}=p\,\alpha_{n+1}^{\mathrm{syn}}.
 \end{equation}
 \item Put
 \begin{equation}\label{eq:integral-syntomic-generic-lift}
  \widehat{\mathfrak a}_n=\eta_n^*\alpha_n^{\mathrm{syn}}
  \in H^2_{\mathrm{cont}}(K,\Zp(2)).
 \end{equation}
 Then the geometric lift is the integral cup-product Galois symbol and coincides with the normalized torsion lift:
 \begin{equation}\label{eq:integral-syntomic-generic-comparison}
  \widehat{\mathfrak a}_n=h_K^2(\alpha_n)
  =\widetilde{\mathfrak a}_n,
  \qquad \ord(\widehat{\mathfrak a}_n)=p^n.
 \end{equation}
 In particular,
 \begin{equation}\label{eq:integral-syntomic-generic-properties}
  c_K(\widehat{\mathfrak a}_n)=\mathfrak a_n,
  \qquad p^{n-1}\widehat{\mathfrak a}_n\neq0,
  \qquad \varphi^*\widehat{\mathfrak a}_n=p\,\widehat{\mathfrak a}_{n+1}.
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Compatibility of~\eqref{eq:integral-syntomic-chern} with reduction modulo $p^r$ identifies the finite-coefficient first Chern class of a unit with the Kummer class used in~\eqref{eq:syntomic-kummer}; see \cite[Example~1.5]{BhattMathewTateTwists} and \cite[Proposition~8.4.14]{BhattLurieAbsolute}.  Multiplicativity of the syntomic complexes then gives part~(a).  Part~(b) follows from naturality of~\eqref{eq:integral-syntomic-chern}, the identities $\varphi(q)=q^p$ and $\varphi(f_n)=f_{n+1}$, and multiplicativity of pullback.

For part~(c), the generic-fibre comparison is a map of graded commutative ring objects and its weight-one composition with $c_1^{\mathrm{syn}}$ is the \'etale first Chern class \cite[Theorem~8.3.1 and the diagram preceding Proposition~8.4.14]{BhattLurieAbsolute}.  For a unit $u\in K^\times$, Construction~8.2.5 and Remark~7.2.2 of \cite{BhattLurieAbsolute} identify this \'etale Chern class with the compatible sequence
\[
 \bigl(u\bmod (K^\times)^{p^r}\bigr)_{r\geq1}
 \in\Lim_r K^\times/(K^\times)^{p^r}
 =H^1_{\mathrm{cont}}(K,\Zp(1)).
\]
This is precisely $h_K^1(u)$ in Tate's normalization.  Multiplicativity of generic-fibre restriction therefore gives the integral identity
\[
 \widehat{\mathfrak a}_n
 =h_K^1(q)\smile h_K^1(f_n)
 =h_K^2(\alpha_n),
\]
and Proposition~\ref{prop:integral-galois-symbol-comparison} identifies the right-hand side with $\Theta_K(\alpha_n)=\widetilde{\mathfrak a}_n$.  Since $p^n\alpha_n=0$, functoriality of $h_K^2$ gives $p^n\widehat{\mathfrak a}_n=0$.  On the other hand, part~(a), the generic-fibre formula in Proposition~\ref{prop:qdr-syntomic-realization}, and Corollary~\ref{cor:inverse-limit-galois-symbols} give
$c_K(\widehat{\mathfrak a}_n)=\mathfrak a_n$ and $p^{n-1}\mathfrak a_n\neq0$.  Thus $\widehat{\mathfrak a}_n$ has exact order $p^n$.  The Frobenius identity follows from part~(b) and naturality of generic-fibre restriction; it also agrees with Proposition~\ref{prop:qdr-frobenius-compatibility}(c) because $\widehat{\mathfrak a}_n=\widetilde{\mathfrak a}_n$.
\end{proof}

\begin{remark}\label{rem:syntomic-realization-scope}
The integral class~\eqref{eq:integral-syntomic-symbol} is constructed directly from a map of complexes, so its existence does not depend on choosing a lift in the Milnor exact sequence for the finite-coefficient cohomology groups.  The equality $\widehat{\mathfrak a}_n=\widetilde{\mathfrak a}_n$ is instead supplied by the integral Bockstein comparison in Proposition~\ref{prop:integral-galois-symbol-comparison}, not merely by equality of finite-coefficient images.  Proposition~\ref{prop:integral-syntomic-realization} asserts exact order $p^n$ only for the generic continuous class $\widehat{\mathfrak a}_n$; it does not assert that the integral syntomic class $\alpha_n^{\mathrm{syn}}$ on $U_n$ is itself killed by $p^n$.  The proposition also does not construct a syntomic or prismatic residue at $\mathfrak q_n$, since that divisor is removed from $U_n$.  The nonzero diagonal residue is instead recovered after generic-fibre restriction by Proposition~\ref{prop:general-galois-residue}.
\end{remark}

\subsection{Weight-two realization of the cyclotomic trace}

For a qcqs scheme $X$ and units $u,v\in\mathcal O(X)^\times$, write
\begin{equation}\label{eq:k-theory-steinberg-symbol}
 \sigma_X(u,v)=[u]\smile[v]\in K_2(X),
\end{equation}
where $[u],[v]\in K_1(X)$ are the unit classes.  The $p$-completed motivic filtration on algebraic $K$-theory has a multiplicative filtered refinement of the map to Selmer $K$-theory,
\begin{equation}\label{eq:selmer-filtered-trace}
 \operatorname{Fil}_{\mathrm{mot}}^\bullet K(X;\Zp)
 \longrightarrow
 \operatorname{Fil}_{\mathrm{mot}}^\bullet K^{\mathrm{Sel}}(X;\Zp),
\end{equation}
and its weight-$i$ graded piece is the motivic--syntomic comparison; see \cite[Example~4.6]{BouisWeibelProjective}.  Bhatt--Lurie's identification
\begin{equation}\label{eq:selmer-graded-syntomic}
 \operatorname{gr}_{\mathrm{mot}}^i K^{\mathrm{Sel}}(X;\Zp)
 \simeq R\Gamma_{\mathrm{syn}}(X,\Zp(i))[2i]
\end{equation}
from \cite[Remark~8.4.3]{BhattLurieAbsolute} therefore gives a weight-two syntomic realization of the symbol~\eqref{eq:k-theory-steinberg-symbol}, denoted by
\[
 \operatorname{trc}^{\mathrm{syn}}_{X,2}\bigl(\sigma_X(u,v)\bigr)
 \in H^2_{\mathrm{syn}}(X,\Zp(2)).
\]
Here the filtration-two lift is obtained by multiplying the filtration-one unit classes; no assertion is made that an arbitrary element of $K_2(X)$ lies in filtration two.

\begin{proposition}\label{prop:general-symbol-trace}
For every qcqs scheme $X$ and all $u,v\in\mathcal O(X)^\times$, the following statements hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item The weight-two syntomic realization is the cup product of first Chern classes:
 \begin{equation}\label{eq:general-symbol-trace-formula}
  \operatorname{trc}^{\mathrm{syn}}_{X,2}\bigl(\sigma_X(u,v)\bigr)
  =c_{1,X}^{\mathrm{syn}}(u)\smile c_{1,X}^{\mathrm{syn}}(v).
 \end{equation}
 \item The formation of this class is natural in $X$.  Moreover, projection from Selmer $K$-theory to $\TC$ identifies its image in the weight-two BMS graded piece with the weight-two component of the $p$-completed cyclotomic trace of $\sigma_X(u,v)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The motivic first Chern class gives a natural filtration-one refinement of a unit class.  Multiplicativity of the motivic filtration therefore gives a filtration-two refinement of $\sigma_X(u,v)$ whose weight-two graded class is
$c_{1,X}^{\mathrm{mot}}(u)\smile c_{1,X}^{\mathrm{mot}}(v)$; see \cite[Definition~4.1 and Remark~4.4]{BouisWeibelProjective}.  Applying~\eqref{eq:selmer-filtered-trace} and then~\eqref{eq:selmer-graded-syntomic} gives the weight-two syntomic realization.  The comparison sends each motivic first Chern class to the syntomic first Chern class by \cite[Example~4.6]{BouisWeibelProjective}, and multiplicativity gives part~(a).  Naturality follows from naturality of the filtered map and of~\eqref{eq:selmer-graded-syntomic}.

Clausen--Mathew define Selmer $K$-theory as
$K^{\mathrm{Sel}}=L_1K\times_{L_1\TC}\TC$ and prove that the natural map $K\to K^{\mathrm{Sel}}$ factors both the localization $K\to L_1K$ and the cyclotomic trace $K\to\TC$ \cite[Definition~6.1]{ClausenMathewHyperdescent}.  On smooth $\Z$-algebras, the filtered cyclotomic trace is supplied by \cite[Theorem~3.15]{BouisMotivic}.  The BMS filtration is unchanged by derived $p$-completion, and its description by $p$-completed left Kan extension identifies it with the corresponding Selmer filtration, compatibly with that filtered trace \cite[Theorem~2.25(2) and Proposition~3.16]{BouisMotivic}; on $p$-complete inputs, the graded-piece identification is also stated in \cite[Remark~8.4.2]{BhattLurieAbsolute}.  Zariski descent gives the qcqs formulation.  Thus projection from Selmer $K$-theory to $\TC$ has the required filtered refinement, and its composite with $K\to K^{\mathrm{Sel}}$ is the filtered cyclotomic trace.  Passing to weight-two graded pieces proves the final assertion in part~(b).  This projection records only the BMS, or formal-completion, part of the full syntomic graded piece in~\eqref{eq:selmer-graded-syntomic}.
\end{proof}

\begin{corollary}\label{cor:cyclotomic-symbol-trace-realization}
Let $\sigma_n=\sigma_{U_n}(q,f_n)\in K_2(U_n)$.  Then
\begin{equation}\label{eq:cyclotomic-symbol-trace-realization}
 \operatorname{trc}^{\mathrm{syn}}_{U_n,2}(\sigma_n)
 =\alpha_n^{\mathrm{syn}}.
\end{equation}
Consequently, generic-fibre restriction sends this weight-two trace class to
$h_K^2(\alpha_n)=\widetilde{\mathfrak a}_n$, whose order is exactly $p^n$, and
\begin{equation}\label{eq:trace-frobenius-compatibility}
 \Phi_n^*\operatorname{trc}^{\mathrm{syn}}_{U_n,2}(\sigma_n)
 =p\,\operatorname{trc}^{\mathrm{syn}}_{U_{n+1},2}(\sigma_{n+1}).
\end{equation}
The same cup-product formula applies to the open models $U_{n,k}$ over every unramified Witt-vector base in Proposition~\ref{prop:witt-base-families}.
\end{corollary}

\begin{proof}
Equation~\eqref{eq:cyclotomic-symbol-trace-realization} is the special case $u=q$, $v=f_n$ of~\eqref{eq:general-symbol-trace-formula}, using the definition~\eqref{eq:integral-syntomic-symbol}.  The generic-fibre assertions then follow from Proposition~\ref{prop:integral-syntomic-realization}(c).  For Frobenius, naturality in Proposition~\ref{prop:general-symbol-trace}(b) and covariance of $K$-theory under $\varphi:R_n\to R_{n+1}$ give
\[
 \Phi_n^*\operatorname{trc}^{\mathrm{syn}}_{U_n,2}(\sigma_n)
 =\operatorname{trc}^{\mathrm{syn}}_{U_{n+1},2}
 \bigl(\sigma_{U_{n+1}}(q^p,f_{n+1})\bigr)
 =p\,\operatorname{trc}^{\mathrm{syn}}_{U_{n+1},2}(\sigma_{n+1}).
\]
This also agrees with~\eqref{eq:integral-syntomic-frobenius}.  The final statement is another application of Proposition~\ref{prop:general-symbol-trace}(a).
\end{proof}

\begin{remark}\label{rem:trace-integral-not-lim1}
Proposition~\ref{prop:general-symbol-trace} uses a multiplicative map of filtered spectra, not an inference from equality of cohomology classes modulo $p^r$ for every $r$.  Thus its integral $p$-adic assertion does not depend on a detectability hypothesis for the kernel of a map to an ordinary inverse limit.  It also does not identify the full map on $K_2(U_n)$ with a single syntomic cohomology group: the formula concerns the canonical weight-two lifts of Steinberg symbols.
\end{remark}
\section{Stable-categorical formulation}\label{sec:stable}

Let $\operatorname{Sp}$ denote the stable $\infty$-category of spectra, and let $H(A)$ denote the Eilenberg--Mac Lane spectrum of an abelian group $A$.  Derived inverse limits in $\operatorname{Sp}$ are written $\Rlim$.

\begin{theorem}[Milnor exact sequence]\label{thm:milnor-spectra}
For a tower $(E_n)$ of spectra and every integer $s$, there is a natural exact sequence
\begin{equation}\label{eq:milnor-spectra}
 0\longrightarrow\LimOne_n\pi_{s+1}(E_n)
 \longrightarrow\pi_s\bigl(\Rlim_nE_n\bigr)
 \longrightarrow\Lim_n\pi_s(E_n)\longrightarrow0.
\end{equation}
In particular, for a tower $(A_n)$ of abelian groups,
\begin{equation}\label{eq:lim1-pi-minus-one}
 \LimOne_n A_n\cong\pi_{-1}\bigl(\Rlim_nH(A_n)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
The first assertion is the Milnor sequence for homotopy limits of spectra; see \cite[Chapter~IX]{BousfieldKan}.  For the second, apply~\eqref{eq:milnor-spectra} with $E_n=H(A_n)$ and $s=-1$.  Since $\pi_0H(A_n)=A_n$ and $\pi_{-1}H(A_n)=0$, the sequence reduces to~\eqref{eq:lim1-pi-minus-one}.
\end{proof}

\begin{corollary}\label{cor:stable-main}
For $K=\Frac(\Zp[[x]])$, set
\[
 \mathscr H_K=\Rlim_n H\!\left(H^1(K,\mu_{p^n}^{\otimes2})\right).
\]
Then $\pi_{-1}(\mathscr H_K)\neq0$.  More generally, the same conclusion holds for the fraction field of any cyclotomic Frobenius datum.
\end{corollary}

\begin{proof}
Equation~\eqref{eq:lim1-pi-minus-one} identifies $\pi_{-1}(\mathscr H_K)$ with the derived limit proved nonzero in Theorem~\ref{thm:main-cohomology}.  The general assertion follows in the same way from Corollary~\ref{cor:general-cohomology}.
\end{proof}

\begin{remark}\label{rem:stable-meaning}
The Roos cokernel is therefore the degree $-1$ homotopy group of a genuine stable object.  This permits the obstruction to be studied through fiber sequences, localizations, and sheaves of spectra.  It does not assert that $\mathscr H_K$ is a prismatic or syntomic spectrum.
\end{remark}

\begin{remark}\label{rem:continuous-k}
Continuous $K$-theory and nuclear modules provide a natural setting for inverse limits of localizing invariants.  Efimov identifies the $K$-theory of nuclear modules on a noetherian affine formal scheme with the classical inverse limit of the $K$-theory of its infinitesimal fibers \cite{EfimovInverseLimits}.  The tower in the present paper is instead formed from torsion subgroups and finite Galois coefficients; no identification with that continuous $K$-theory theorem is claimed.
\end{remark}
\section{Open problems}\label{sec:questions}

The syntomic sheaves $\Z_p(i)$ and the motivic filtration on topological Hochschild homology and its variants were constructed in \cite{BhattMorrowScholzeTHH}.  Proposition~\ref{prop:general-symbol-trace} and Corollary~\ref{cor:cyclotomic-symbol-trace-realization} use the subsequent filtered cyclotomic-trace formalism to identify the open-model syntomic symbols with weight-two trace classes.  The remaining problem at the removed cyclotomic divisors is instead a residue comparison, which is not supplied by the algebraic arguments above.

\begin{remark}\label{rem:existing-syntomic-comparisons}
The finite-coefficient generic-fibre comparison used in Proposition~\ref{prop:qdr-syntomic-realization} does not directly supply the residue maps required below.  Nizio\l's logarithmic syntomic Chern classes are constructed for semistable schemes over a complete discrete valuation ring, or smooth schemes with a horizontal normal-crossings divisor, and are compatible with Gysin sequences and period maps; the comparison includes the explicit factors $p^{mi}$ and $p^{(m+1)i}$ \cite[Theorem~1.1 and Remark~1.2]{NiziolRegulators}.  Asakura--Sato construct compatible syntomic and \'etale residue mappings in their semistable Tate-curve setting \cite[Sections~4.2--4.4]{AsakuraSato}; their general period-map theorem also carries properness and embedding-system hypotheses \cite[Condition~2.2.3 and Theorem~2.2.15]{AsakuraSato}.  These results require additional geometric input before they can be applied to the cyclotomic symbols on $\Frac(\Zp[[x]])$.

At the prismatic level, the Gysin maps of \cite[Theorem~3.22]{BindaLundemoMericiPark} require a closed immersion which is locally the $p$-completion of a closed immersion of smooth schemes over the base.  For $Z_n=\operatorname{Spf}(\Zp[[x]]/(f_n))$ over $\operatorname{Spf}(\Zp)$, the special fibre is
\[
 \Fp[[x]]/(x^{d_n}),\qquad d_n=p^{n-1}(p-1)>1,
\]
by~\eqref{eq:fn-mod-p}, so this smoothness hypothesis does not hold.  The cited theorem therefore does not itself construct a prismatic residue at $\mathfrak q_n$.
\end{remark}

\begin{problem}\label{prob:prismatic-residue}
Construct syntomic or prismatic residue maps compatible, through the classical comparison in Proposition~\ref{prop:general-galois-residue}, with the tame-symbol formula~\eqref{eq:diagonal-residues}.  If these constructions exist, determine whether Theorem~\ref{thm:main-cohomology} admits a proof inside the derived limit of syntomic complexes.  Neither the equality $\widehat{\mathfrak a}_n=\widetilde{\mathfrak a}_n$ nor the weight-two trace formula in Corollary~\ref{cor:cyclotomic-symbol-trace-realization} supplies this residue comparison.
\end{problem}

Bhatt--Lurie describe prismatic crystals as quasi-coherent sheaves on the Cartier--Witt stack \cite{BhattLurieAbsolute}.  This suggests the following geometric formulation.

\begin{problem}\label{prob:cartier-witt}
Construct a quasi-coherent complex $\mathscr E$ on the Cartier--Witt stack, together with sections $e_n$, such that evaluation over the $q$-de Rham prism recovers the classes $\alpha_n$ and the divisors $(f_n)$.  Determine whether Frobenius pullback on $\mathscr E$ is compatible with $f_n=\varphi^{n-1}(f_1)$, and whether the resulting residue formalism detects the nonvanishing in Corollary~\ref{cor:stable-main}.
\end{problem}

\begin{problem}\label{prob:witt-realization}
Determine whether the connecting class $\mathcal C$ of Definition~\ref{def:connecting-class} admits a natural realization in a weight-two cohomology theory for regular $\Z$-algebras, compatible with Frobenius operators and restriction to prime-power truncation sets.  In particular, determine whether the mixed difference
\[
 B_{q\ell}-B_q-B_\ell
\]
measures a coherence defect between Frobenius lifts at distinct primes.  The algebraic nonvanishing and nonseparation results of Section~\ref{sec:witt-total} do not themselves construct such a realization.
\end{problem}

\begin{problem}\label{prob:classify-data}
Classify the cyclotomic Frobenius data of Definition~\ref{def:cyclotomic-frobenius-datum} beyond the unramified Witt-vector families of Proposition~\ref{prop:witt-base-families}, the Breuil--Kisin prism-base families of Proposition~\ref{prop:breuil-kisin-families}, and the exclusion and classification results in Proposition~\ref{prop:no-ramified-frobenius-lift} and Theorem~\ref{thm:lt-complete-classification}.  The latter completely determines every datum whose divisor orbit is a standard Lubin--Tate division tower, including its arbitrary initial unit and its Frobenius lift, and shows that precisely one coordinate-isomorphism class occurs.  The classification on other regular unique factorization domains, and for divisor orbits not arising from a standard Lubin--Tate division tower, remains open.  Corollary~\ref{cor:no-ramified-power-series-lift} excludes every datum on $\mathcal O_K[[x]]$ for finite ramified $K/\Qp$.
\end{problem}

\begin{problem}\label{prob:reduced-structure}
For $K=\Frac(\Zp[[x]])$, determine the full structure of $T/T_{\mathrm{div}}$ and the kernel of $\overline\rho$ in Theorem~\ref{thm:reduced-split}.  Equivalently, determine the quotient of $H^2_{\mathrm{cont}}(K,\Zp(2))\{p\}$ by its maximal divisible subgroup, using Corollary~\ref{cor:continuous-torsion-split}.  Describe a complement to the explicit direct summand $\bigoplus_{n\geq1}\Z/p^n\Z$, and determine whether further Frobenius families produce independent summands.
\end{problem}

\end{document}